\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two-step nilpotent counterexamples to Milovanov's conjecture on quadratic Poisson-commutative families},
  pdfauthor={Qian Peng and Peiwei Wu}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pf}{Pf}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\forms}{\Lambda^2 V^*}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\title{Two-step nilpotent counterexamples\\
to Milovanov's conjecture on\\
quadratic Poisson-commutative families}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For the free two-step nilpotent Lie algebra $L_n$ on $n\ge3$ generators over any field of characteristic zero, the maximum transcendence degree of a Poisson-commutative family of polynomials of degree at most two in $S(L_n)$ is $N+2$, where $N=\binom{n}{2}$. Completeness requires $N+b$, with $b=\lceil n/2\rceil$. Thus every $n\ge5$ refutes the quadratic bound attributed to Milovanov for solvable Lie algebras. For $L_5$ and a fourteen-dimensional central quotient the least generating degree for completeness is three.

In coordinates $(x,Z)\in L_n^*=V^*\oplus\Lambda^2 V^*$ we fix $x$ and homogenize the $x$-gradients to obtain linear maps $Z\mapsto F(Z)\in V$ with mutually $Z$-orthogonal values. At a rank-two form $Z=a\wedge c$, first variation forces any two such values in $\operatorname{rad} Z$ to be dependent, and a bidegree argument in $a,c$ shows that the $F(Z)$ span at most a plane for every $Z$.

For a regular frozen argument and $d\ge1$, a complete algebra in involution for the Lie--Poisson and frozen brackets contains at most $N+\min\{b,d\}$ algebraically independent polynomials of degree at most $d$. This bound is sharp for every $d$. Suppose now that $n$ is even. For a rank-two frozen form the least generating degree equals the single-bracket minimum on $L_{n-1}$. For a regular argument, lines in $V$ parametrize the Lie--Poisson centralizers of complete bi-involutive algebras generated in degrees at most $b$.
\end{abstract}

\section*{The degree question}

On the dual of the free two-step nilpotent Lie algebra \(L_5\) the
brackets are \(\{x_i,x_j\}=z_{ij}\) for \(1\le i<j\le5\), with all
ten \(z_{ij}\) central. Adjoining \(x_1\) and
\(g=z_{13}x_2-z_{12}x_3\) gives twelve independent polynomials.
They commute since \(\{x_1,g\}=z_{13}z_{12}-z_{12}z_{13}=0\).
The alternating form \(Z=(z_{ij})\) pairs the \(x\)-gradients of
commuting functions to zero. Generically \(Z\) has rank four, so a
maximal isotropic space has dimension three. We need three directions
beyond the ten central coordinates for completeness. Can all thirteen
polynomials have degree at most two?

At \(Z_*\) with \(z_{12}=z_{34}=1\) and all other entries above
the diagonal zero, the two gradients are \(e_1,-e_3\). The radical
supplies \(e_5\), but \(x_5\) fails globally since
\(\{x_1,x_5\}=z_{15}\). One might try to repair \(x_5\) just as we
repaired \(x_3\): the quadratic \(q=z_{12}x_5-z_{15}x_2\) commutes with
\(x_1\) and has gradient \(e_5\) at \(Z_*\), and its bracket with \(g\)
vanishes on every rank-two form, yet along \(Z=\eps^{12}+t\eps^{35}\)
that bracket is \(-t\), so the first variation already detects the
obstruction. The signed maximal Pfaffians of \(Z\) give
a radical vector \(R(Z)\) that moves with \(Z\) and equals \(e_5\)
at \(Z_*\). The cubic \(h=x(R(Z))\) therefore completes the family.
We shall see that degree three is necessary even if we replace
all twelve polynomials.

\begin{samepage}
Throughout, \(k\) is a field of characteristic zero. For a
finite-dimensional Lie algebra \(\mathfrak g\) over \(k\), the
product rule extends its bracket to the Lie--Poisson bracket on
\(S(\mathfrak g)\). A subalgebra is \emph{Poisson-commutative} if
its elements commute pairwise. Such a subalgebra is \emph{complete}
if its transcendence degree over \(k\) equals
\[
 c(\mathfrak g)=\frac{\dim\mathfrak g+\ind\mathfrak g}{2},\qquad
 \ind\mathfrak g=\min_{\xi\in\mathfrak g^*}
 \dim\{u\in\mathfrak g:\xi([u,\mathfrak g])=0\}.
\]
Completeness requires no maximality under inclusion.\par
\end{samepage}

Without a degree restriction, Sadetov's theorem gives a complete
polynomial family for every finite-dimensional Lie algebra over
\(\mathbb C\), as recalled by Molev and Yakimova
\cite[preprint, \S 1.1]{MY}.
For solvable Lie algebras, Korotkevich
\cite[p.~1755, Conjecture~2]{Korotkevich} attributes to Milovanov
the conjecture that linear and quadratic polynomials suffice.
Milovanov's own integrability theorem \cite{Milovanov} allows a broader
class of functions. Ooms gives the subalgebra formulation over an
algebraically closed field of characteristic zero in
\cite[preprint, \S 2.9, Conjecture~30]{Ooms2011} and
\cite[preprint, \S 1.1]{Ooms2018}. He verifies it for nilpotent
algebras of dimension at most seven and for several families of
filiform algebras.

With \(\mathfrak g\) in degree one, let \(m_d(\mathfrak g)\) denote
the largest transcendence degree of a Poisson-commutative subalgebra
generated in total degrees at most \(d\), for \(d\ge1\) an integer.
We allow inhomogeneous, redundant and even infinite generating sets.
Products may have arbitrary degree, and the vanishing of the bracket
makes ordinary and Poisson generation equivalent.
We call a family quadratic if each member has degree at most two.

\begin{theorem}\label{thm:main}
Let \(V\) have dimension \(n\ge1\) over \(k\), and let
\[
 L_n=V\oplus\Lambda^2 V,\qquad
 [u,v]=u\wedge v\quad(u,v\in V),\qquad [\Lambda^2 V,L_n]=0.
\]
Put \(N=\binom n2\) and \(b=\lceil n/2\rceil\). Then
\[
 \dim L_n=N+n,\qquad \ind L_n=N+2b-n,\qquad c(L_n)=N+b,
\]
\[
 m_1(L_n)=N+1,\qquad m_2(L_n)=N+\min\{2,b\},\qquad
 m_b(L_n)=N+b .
\]
In particular, a complete quadratic family exists exactly when
\(n\le4\). For \(L_5\) the dimension is \(15\), the index is \(11\)
and the first three maxima are \(11,12,13\), respectively.
\end{theorem}

Since \(L_n\) is solvable, Theorem~\ref{thm:main} disproves the
quadratic conjecture even over \(\mathbb C\). The deficit
\(\lceil n/2\rceil-2\) for \(n\ge5\) is unbounded. On \(L_5\) it
persists after imposing a central relation of rank four.
The resulting fourteen-dimensional quotient
has \(m_1=10,\ m_2=11,\ m_3=12\) (Theorem~\ref{thm:quot}).

Every alternating form \(Z\) on \(V\) admits an isotropic space of
dimension \(b\). The obstruction lies in how its basis varies with \(Z\).
Once \(x\) is fixed, the \(x\)-gradients of quadratics are affine
in \(Z\). A common homogenization turns them into linear maps
\(F:\forms\to V\) without losing independence at a chosen point.
On a simple form \(Z=a\wedge c\), isotropy says that the two rows
of pairings with \(a\) and \(c\) have joint rank at most one.
This test alone permits both rows to vanish identically while two
of the maps pair to one at \(Z_*\). The missing information comes
from the first variation of the pairing off the locus of simple forms.

This variation limits the space of maps missed by both rows to
dimension one. If at least three maps are independent, the separate
degrees in \(a,c\) then force a common linear factor \(a(v)\) in
the first row. The remaining maps on a complement of \(kv\) have so
little freedom that a nonzero combination takes the form \(h(Z)v\), and
cancelling \(h\) in the original isotropy identities recovers
\(Z(v,F(Z))=0\) for every map and every form. Modulo \(kv\) the values
at any given \(Z\) span at most a line (Proposition~\ref{prop:plane}).

The cubic \(h\) on \(L_5^*\) also leads back to our quadratic \(g\).
Shifting just the entry \(z_{45}\), that is, taking
\(A=\eps^{45}=\eps^4\wedge\eps^5\) in the dual basis, gives
\[
 x(R(Z+tA))=h+t(z_{23}x_1-g),\qquad g=z_{13}x_2-z_{12}x_3 .
\]
The coefficient of \(t\) recovers \(g\) up to sign and a central
multiple of \(x_1\). The same shift singles out a constant bracket
whose only nonzero coordinate pairing, up to skewness, is
\(\{x_4,x_5\}_A=1\). Neither \(x_1\) nor \(g\) involves \(x_4\) or
\(x_5\), so \(x_1,g,h\) commute for this bracket as well.

In general, freezing the Lie--Poisson bracket at \(\xi\in L_n^*\)
gives the constant bracket with value \(\xi([u,v])\) on linear
functions \(u,v\). It depends only on \(A=\xi|_{\Lambda^2 V}\in\forms\).
We call \(A\) regular if it has maximal rank, equivalently if \(\xi\)
is regular. A family is \emph{bi-involutive} if its members commute
pairwise for both brackets. On any fixed odd-dimensional subspace,
pairing the coefficients of the shifted Pfaffian vector with \(x\)
gives a bi-involutive family. Completeness still means transcendence
degree \(N+b\).

Lobzin \cite[p.~134]{Lobzin} formulates the analogous quadratic
conjecture for complete bi-involutive families on nilpotent Lie algebras
and anticipates counterexamples in dimension seven. For \(n\ge5\),
Theorem~\ref{thm:main} rules this out on \(L_n\) for every frozen argument.

Our complete family on \(L_5^*\) still contains twelve independent
polynomials of degree at most two. The number of independent
low-degree elements can depend on the algebra. For instance, raising
the members of a homogeneous complete bi-involutive family to their
\((d+1)\)-st powers preserves transcendence degree, yet the resulting
algebra contains only constants in degrees at most \(d\). For fixed
\(A\) we therefore maximize the length of an algebraically independent
list in these degrees over all complete bi-involutive algebras.
The first \(d\) for which this length reaches \(N+b\) is the least
generating degree for completeness.

\begin{theorem}\label{thm:bi}
For each \(A\in\forms\) there is a complete bi-involutive family on
\(L_n^*\) consisting of the \(N\) central coordinates and one polynomial
of each degree \(1,\ldots,b\). Put \(s=\lfloor\dim(\rad A)/2\rfloor\).
For each integer \(d\ge1\), any algebraically independent list of
polynomials of degree at most \(d\) contained in a complete bi-involutive algebra
has length at most
\begin{equation}\label{eq:filtered}
 N+\min\{b,\max\{s+1,d\}\}.
\end{equation}
This bound is attained for \(d\ge s+1\). For regular \(A\) it is
\(N+\min\{b,d\}\) for all \(d\ge1\).
For \(A\ne0\) and \(1\le d\le s+1\), the exact maximum length,
over all such algebras, is
\begin{equation}\label{eq:smaller}
 N+m_d(L_{2s+1})-\binom{2s+1}{2}.
\end{equation}
For \(A=0\) the maximum length is \(m_d(L_n)\) for every \(d\).

The least \(d\) for which some complete bi-involutive algebra admits
generators of degree at most \(d\) is \(b\) if \(n\le6\), if
\(\rank A\ge4\), or if \(n\) is odd and \(A\ne0\).
For even \(n\) and \(\rank A=2\), it equals the least generating
degree for completeness on \(L_{n-1}\) with the single bracket.
\end{theorem}

For \(A=\eps^{45}\) on five generators we have \(s=1\), so
\eqref{eq:filtered} allows twelve independent polynomials even in
degree one. Here \eqref{eq:smaller} gives the sharper value
\(10+m_1(L_3)-3=11\). The ten central coordinates followed by
\(x_1,g,h\) attain all three maxima even when we require commutation
for both brackets.

The construction combines the shift of a Pfaffian invariant in odd
dimension with a family on the stabilizer, as in Lobzin
\cite[\S 3, Theorem~2]{Lobzin2025}. For a different reduction for two
brackets see \cite{Lobzin2026}. In odd dimension with \(A\) regular,
maximality of the shift algebra over an algebraically closed field
\cite[Theorem~3.2]{PY} also gives the degree bound.

Our direct argument over \(k\) treats singular \(A\) as well.
In odd dimension the coefficients of the moving radical vector
control the gradients modulo \(\rad A\). In even dimension the
generic form \(Z+tA\) is invertible, and we recover a common
direction on the hypersurface \(\Pf(Z+tA)=0\) by differentiating
the adjugate identity. For nonzero singular frozen forms \(A\) in even dimension, the leading
coefficient of this Pfaffian imposes a further restriction on the degrees.
The reduction to a single bracket in \eqref{eq:smaller} leaves open
the general determination of \(m_d(L_n)\) for \(3\le d<b\).

For regular \(A\) the same argument identifies the Lie--Poisson
centralizer of a complete bi-involutive algebra. In odd dimension
it is generated by the central coordinates and the coefficients of
\(x(R(Z+tA))\). In even dimension the centralizers of algebras
generated in degrees at most \(b\) are parametrized by lines in \(V\)
(Proposition~\ref{prop:rigidity}).
Appendix~\ref{sec:cubic} returns to \(L_5\) and gives an independent
proof of the quadratic obstruction by classifying cubic two-forms.

\section{From polynomial generators to isotropic vectors}\label{sec:reduction}

The central coordinates play two roles. They contribute independent
functions to every family we construct, and their values specify the
alternating form that pairs the remaining gradients. In \(L_n\) all
brackets are central, so Jacobi holds and the nilpotency class is at
most two. Freeness follows because a linear map on \(V\) into any Lie
algebra of class at most two extends uniquely by sending \(u\wedge v\)
to the bracket of the images of \(u,v\).

Relative to a basis \(e_1,\ldots,e_n\) of \(V\) with dual basis
\(\eps^1,\ldots,\eps^n\), a point \((x,Z)\in V^*\oplus\forms=L_n^*\)
has coordinates \(x_i=x(e_i)\) and \(z_{ij}=Z(e_i,e_j)\) for \(i<j\).
We use \(z_{ji}=-z_{ij}\), \(z_{ii}=0\), and
\(\eps^{ij}=\eps^i\wedge\eps^j\), with insertion in the first slot.
Since the \(z_{ij}\) are central for both brackets, the product rule
involves only the gradients \(\partial_x f=\sum_i f_{x_i}e_i\). It gives
\begin{equation}\label{eq:bracket}
 \{f,g\}=Z(\partial_x f,\partial_x g),\qquad
 \{f,g\}_A=A(\partial_x f,\partial_x g).
\end{equation}
The stabilizer of \((x,Z)\) is \(\rad Z\oplus\Lambda^2 V\), where
\(\rad Z=\{u:Z(u,-)=0\}\). Splitting off nondegenerate planes puts
\(Z\) in paired normal form, a sum of wedges of disjoint pairs of
basis covectors. Its maximum rank \(2\lfloor n/2\rfloor\) gives the
index and the completeness threshold in Theorem~\ref{thm:main}.
At this rank an isotropic space has dimension at most \(b\), since
its image in the symplectic quotient by \(\rad Z\) has at most half
the dimension of that quotient. Equality requires the space to contain
\(\rad Z\).

A property holds generically if it holds on a nonempty Zariski open
set. Since \(k\) is infinite, a finite product of nonzero polynomials
is nonzero somewhere over \(k\), and polynomial identities on such
an open set hold everywhere.

\begin{lemma}\label{lem:jac}
Let \(K=k(t_1,\ldots,t_n)\) be a rational function field. Elements
\(f_1,\ldots,f_s\in K\) are algebraically independent over \(k\) exactly
when their Jacobian rows in the coordinates \(t_j\) are independent
over \(K\).
\end{lemma}
\begin{proof}
A nonzero relation of least total degree has some nonzero partial
derivative in characteristic zero. By minimality this derivative
remains nonzero on the list, so differentiating the relation gives a
nontrivial dependence among the rows.

Conversely, an independent list extends to a transcendence basis by
adjoining some of the coordinates. On the field generated by this
basis, differentiation with respect to \(f_i\) extends to a derivation
\(D_i\) of \(K\) by separability. In fact, at each algebraic adjunction
of a root \(u\) with minimal polynomial \(P\), the prescription
\[
 D_i(u)=-\frac{(D_i P)(u)}{P'(u)}
\]
kills the defining relation, with \(D_i P\) acting on coefficients
and \(P'(u)\ne0\). It therefore defines the extension on the quotient
and its fraction field. By the chain rule, multiplying a relation
among the Jacobian rows by the column \((D_i(t_j))_j\) extracts its
\(i\)-th coefficient, which must vanish.
\end{proof}

Over \(K=k(x,Z)\) both formulas in \eqref{eq:bracket} extend by the
quotient rule. For a Poisson-commutative algebra \(B\), let \(H\)
be the \(K\)-span of the \(x\)-gradients of any generating set.
The full Jacobian rows span the differentials of \(\operatorname{Frac}B\)
by the chain rule, even for an infinite generating set, since each
rational expression uses only finitely many generators.
Lemma~\ref{lem:jac} identifies their rank with \(\trdeg_k B\).
Discarding the \(N\) central columns costs at most \(N\) dimensions,
and \(H\) is \(Z\)-isotropic by \eqref{eq:bracket}. Hence
\begin{equation}\label{eq:projection}
 \trdeg_k B-N\ \le\ \dim_K H\ \le\ b .
\end{equation}
For a complete bi-involutive algebra, \(H\) has dimension \(b\) and
is isotropic for both \(Z\) and \(A\).

Affine-linear generators have constant \(x\)-gradients. Any two
independent vectors pair to one under some alternating form, so these
gradients span at most a line. The central coordinates together with
\(x_1\) therefore attain \(m_1(L_n)=N+1\).

For quadratic generators the gradients are affine-linear, and
discarding their constant terms can cost us a direction. In the
opening example we would lose the gradient of \(x_1\) altogether.
A common homogenization avoids this loss. Suppose that \(B\) has
quadratic generators and \(\trdeg_k B>N+2\). By \eqref{eq:projection}
three gradients are independent at some \((x_0,Z_0)\), where we may
require \(Z_0\) to have maximal rank. In particular \(b\ge3\) and \(Z_0\ne0\).
At \(x=x_0\) the gradients have the form \(a_i+F_i(Z)\), with
\(F_i:\forms\to V\) linear. Evaluating the bracket at \(tZ\) and
cancelling \(t\) gives
\[
 Z(a_i+tF_i(Z),a_j+tF_j(Z))=0 .
\]
All three coefficients vanish, including the sum of the two mixed
terms. We may therefore multiply every \(a_i\) by the same linear
functional \(\ell(Z)\), normalized by \(\ell(Z_0)=1\), to obtain
\begin{equation}\label{eq:triple}
 G_i(Z)=\ell(Z)a_i+F_i(Z),\qquad Z(G_i(Z),G_j(Z))=0.
\end{equation}
These linear maps retain the three independent values at \(Z_0\).

Specialization alone gives a useful description in every degree.
For \(d\ge1\), the difference \(M_d(n)=m_d(L_n)-N\) is the
greatest number of polynomial vectors \(G_i(Z)\) of degree
at most \(d-1\) that are independent over \(k(Z)\) and pairwise
orthogonal for \(Z\). For an algebra attaining \(m_d(L_n)\), the
\(x\)-gradients of generators of degree at most \(d\) have a nonzero
minor of order \(M_d(n)\) by \eqref{eq:projection}. Specializing
\(x\) so that the minor remains nonzero gives polynomial vectors
with the required degrees and pairings. Conversely, the functions
\(x(G_i(Z))\) commute by \eqref{eq:bracket} and have \(x\)-gradients
\(G_i(Z)\). Adjoining the \(N\) central coordinates therefore gives
an algebraically independent family by Lemma~\ref{lem:jac}.

The advantage of this realization is that we can complete the family
without changing its low-degree members. Over \(k(Z)\) we enlarge
the isotropic span of the \(G_i\) to dimension \(b\) by adjoining
the missing radical directions and completing to a Lagrangian in the
symplectic quotient. Only the additional vectors need their
denominators cleared before we pair them with \(x\).

\section{Isotropy and first variations at rank two}\label{sec:ranktwo}

We call a space \(\mathcal F\) of linear maps \(\forms\to V\)
\emph{isotropic} if \(Z(F(Z),G(Z))=0\) for all \(F,G\in\mathcal F\)
and all \(Z\). The example of \(x_1\) suggests looking first at
families that also commute with a fixed \(x(v)\), \(v\ne0\).
In terms of the maps this means \(Z(v,F(Z))=0\).

For a splitting \(V=kv\oplus U\), let \(\theta(v)=1\),
\(\theta|_U=0\), and extend covectors on \(U\) by zero on \(v\).
Linearity gives
\begin{equation}\label{eq:split}
 \begin{aligned}
 Z&=\theta\wedge\eta+\zeta,
      &&\eta\in U^*,\quad \zeta\in\Lambda^2U^*,\\
 F(Z)&=h_F(Z)v+P_F\eta+Q_F\zeta,
      &&P_F:U^*\to U,\quad Q_F:\Lambda^2U^*\to U .
 \end{aligned}
\end{equation}
The condition \(\eta(P_F\eta+Q_F\zeta)=0\) for all \(\eta,\zeta\)
forces \(P_F\) to be skew and \(Q_F=0\). Isotropy now reduces to
\[
 \zeta(P_F\eta,P_G\eta)=0\qquad\text{for all }\eta,\zeta .
\]
At fixed \(\eta\) the projected values span at most a line, so all
values at \(Z\) span at most a plane. In fact the maps \(P_F\) themselves
span at most a line. If some \(P_F\ne0\), skewness
gives it rank at least two, so the linear entries of \(P_F\eta\)
have no common factor. Pointwise dependence makes \(P_G\eta\)
a rational multiple of \(P_F\eta\). The reduced denominator divides
every entry, so the multiplier is polynomial and by degree constant.

A quadratic family need contain no noncentral linear function.
To recover \(v\) from isotropy when \(\dim\mathcal F\ge3\), we shall
use simple forms \(a\wedge c\). Although they span \(\forms\), a
cubic pairing can vanish on all of them without vanishing identically.
On five generators this happens for the maps
\[
 G_j(Z)=z_{12}e_j+z_{2j}e_1-z_{1j}e_2,\qquad j=3,4,5.
\]
For \(Z=a\wedge c\), substitution of \(z_{ij}=a_i c_j-a_j c_i\)
gives \(a(G_j(Z))=c(G_j(Z))=0\), so all three values lie in the
radical. Yet at \(Z_*=\eps^{12}+\eps^{34}\) the three values are
\(e_3,e_4,e_5\), and the first two pair to one. In general
\[
 Z(G_3(Z),G_4(Z))
 =z_{12}(z_{12}z_{34}-z_{13}z_{24}+z_{14}z_{23}).
\]
Along \(Z=\eps^{12}+t\eps^{34}\) this pairing equals \(t\), so its
first derivative at \(\eps^{12}\) already detects the failure of
isotropy.

We call a map \emph{invisible} if its value at every simple form
lies in the radical of that form. The example shows why the next
lemma needs isotropy for all forms.

\begin{lemma}\label{lem:invisible}
In an isotropic space, the maps \(F\) for which
\(F(a\wedge c)\in\rad(a\wedge c)\) for all \(a,c\in V^*\)
form a subspace of dimension at most one.
\end{lemma}
\begin{proof}
At a form \(Z\) with \(F(Z),G(Z)\in\rad Z\), the terms from
differentiating \(F\) and \(G\) both vanish. For every alternating
form \(Y\), isotropy therefore gives
\begin{equation}\label{eq:derivative}
 0=[t]\,(Z+tY)\bigl(F(Z+tY),G(Z+tY)\bigr)=Y(F(Z),G(Z)).
\end{equation}
Since \(Y\) is arbitrary, \(F(Z)\wedge G(Z)=0\).

For invisible maps \(F,G\) with \(F\ne0\), this dependence holds on
every simple form. To see why the factor of proportionality is constant,
we regard \(f=F(a\wedge c)\) as a polynomial vector of bidegree
\((1,1)\). Since simple forms span, \(f\ne0\). Its greatest common divisor
is bihomogeneous, as one sees by comparing the lowest and highest
degrees of factors in each group of variables. Interchanging \(a,c\)
negates \(f\), so the two degrees of the divisor coincide. A
nonconstant divisor of bidegree \((1,1)\) would leave a fixed nonzero
vector annihilated by every \(a\), since \(a(f)=0\).

Consequently \(f\) is primitive in \(k[a,c]\). As for \(P_F\eta\)
above, the rational multiplier taking \(f\) to \(G(a\wedge c)\)
is polynomial, hence constant by bidegree. Spanning gives \(G\in kF\).
\end{proof}

\begin{proposition}\label{prop:plane}
For any isotropic \(\mathcal F\) one has
\(\dim\{F(Z):F\in\mathcal F\}\le2\) at every \(Z\).
More precisely, if \(\dim\mathcal F\ge3\), there is a fixed
\(v\ne0\) with \(Z(v,F(Z))=0\) for every \(F\in\mathcal F\) and \(Z\).
In a splitting \(V=kv\oplus U\) all the projections of the maps to
\(U\) are constant multiples of a single map \(Z\mapsto P(Z(v,-)|_U)\)
with \(P:U^*\to U\) skew.
\end{proposition}
\begin{proof}
Only the case \(\dim\mathcal F=q\ge3\) requires proof. For a basis
\(F_1,\ldots,F_q\) the direction we seek will come from a common
linear factor in the first of the two rows
\[
 u=(a(F_i(a\wedge c)))_i,\qquad w=(c(F_i(a\wedge c)))_i .
\]
Their \(2\times2\) minors vanish by isotropy. Interchanging \(a,c\)
sends \(u\) to \(-w\), so the vanishing of either row would make all
the maps invisible, contrary to Lemma~\ref{lem:invisible}.
Removing the greatest common divisor of the entries of \(u\) gives
a primitive polynomial row \(h\) with
\[
 u=p\,h,\qquad w=p'\,h .
\]
Primitivity puts \(p'\) in \(k[a,c]\) and makes \(h\) unique up to
a nonzero scalar. The interchange therefore preserves \(h\) up to
scale. Its degrees in \(a,c\) must coincide, whereas \(u,w\) have
bidegrees \((2,1),(1,2)\). This leaves only \((0,0)\) and \((1,1)\)
for \(h\). A constant row would annihilate \(q-1\) independent
combinations of the maps, all invisible, again contradicting the
lemma. The remaining bidegree \((1,1)\) forces \(p=a(v)\) for a
fixed \(v\ne0\). In particular
\begin{equation}\label{eq:row}
 a(v)=0\quad\Longrightarrow\quad a(F(a\wedge c))=0
 \qquad(F\in\mathcal F).
\end{equation}

We have found \(v\) on the simple forms. To obtain orthogonality
for every \(Z\), we show that some nonzero member of \(\mathcal F\)
takes all its values in \(kv\). In the splitting \eqref{eq:split},
the choice \(a=\eta,\ c=-\theta\) in \eqref{eq:row} gives
\(\eta(P_F\eta)=0\), so \(P_F\) is skew. For \(a,c\in U^*\),
applying \eqref{eq:row} in both orders puts \(Q_F(a\wedge c)\) in
the radical on \(U\). At \(\eta=0\) isotropy descends to the space
of the \(Q_F\), so Lemma~\ref{lem:invisible} bounds its dimension
by one.

The kernel of \(F\mapsto Q_F\) therefore has dimension at least two.
On this kernel skewness gives \(Z(v,F(Z))=0\), and the fixed-direction
argument above shows that the \(P_F\) span at most a line. Some
nonzero \(F\) consequently has the form \(h_F(Z)v\). In its pairings
with the whole space we can cancel \(h_F\), obtaining
\(Z(v,G(Z))=0\) for every \(G\in\mathcal F\) and every \(Z\).
The same fixed-direction argument on \(\mathcal F\) gives the
asserted structure and the bound on its values.
\end{proof}

The space of maps can itself have arbitrarily large dimension as
\(n\) grows. For instance, all maps \(Z\mapsto h(Z)v\) with \(h\)
linear, together with \(Z\mapsto P\eta\) for a fixed skew \(P\),
span an isotropic space. What rules out \eqref{eq:triple} is the
independence of three \emph{values} at \(Z_0\). Hence
\(m_2(L_n)\le N+2\).

\section{Sharp families and alternating pencils}\label{sec:attain}

To attain the bounds we need isotropic vectors whose degrees increase
one at a time. On an odd-dimensional space the radical supplies one
such vector, and nesting the spaces makes the vectors orthogonal.
For a space \(W\) of dimension \(2m+1\) with volume form \(\Omega_W\),
the Pfaffian vector of a two-form \(X\) is defined by
\begin{equation}\label{eq:R}
 \iota_{R_W(X)}\Omega_W=X^{\wedge m}/m! .
\end{equation}
Insertion identifies \(W\) with the space of \(2m\)-forms. In paired
normal form one sees that \(R_W(X)\) spans the radical at rank \(2m\)
and vanishes at lower ranks. For \(m=0\) the right side is \(1\).

We use Vergne's flag construction starting with the central summand
\cite[preprint, Examples~19(2)]{Ooms2011}. For the corresponding
polarization of the free two-step algebra see Oussa
\cite[preprint, Proposition~7]{Oussa}. The odd-dimensional Casimir
\(x(R_W)\) occurs up to normalization in Sachkov
\cite[preprint, Theorem~2]{Sachkov}.

For \(1\le j\le b\), let \(W_j=\langle e_1,\ldots,e_{2j-1}\rangle\)
with its coordinate volume and set \(v_j=R_{W_j}(Z|_{W_j})\).
Then \(x(v_j)\) has degree \(j\) and commutes with all preceding
functions since \(Z(v_j,W_j)=0\). At the single form
\(Z=\sum_{i=1}^{b-1}\eps^{2i-1,2i}\) we have \(v_j=e_{2j-1}\) for
every \(j\), proving independence together with the central coordinates.
The initial segments of this family attain all three bounds in
Theorem~\ref{thm:main}.

For \(n=5\) the second vector is precisely the map
\(G_3(Z)=z_{23}e_1-z_{13}e_2+z_{12}e_3\) from the preceding section.
In particular \(x(G_3(Z))=z_{23}x_1-g\) is the coefficient of \(t\)
in the shift of the opening cubic by \(\eps^{45}\). With \(R=R_V\) and
\(\Omega=\eps^1\wedge\cdots\wedge\eps^5\), the three functions
to adjoin to the ten central coordinates are
\begin{equation}\label{eq:family}
 f=x_1,\qquad g=z_{13}x_2-z_{12}x_3,\qquad
 h=\sum_{i=1}^5 x_i R_i(Z).
\end{equation}
For the four indices \(a<b<c<d\) other than \(i\), expansion of
\eqref{eq:R} gives
\begin{equation}\label{eq:pf}
 R_i(Z)=(-1)^{i-1}
   (z_{ab}z_{cd}-z_{ac}z_{bd}+z_{ad}z_{bc}).
\end{equation}
The sign records the omitted slot in the volume form. The first
two gradients pair to \(z_{13}z_{12}-z_{12}z_{13}=0\), while \(R(Z)\)
is radical. At \(Z_*=\eps^{12}+\eps^{34}\) we have \(R(Z_*)=e_5\),
the missing direction in the introduction. For the central coordinates
followed by \(f,g,h\), the Jacobian minor on the central columns and
\(x_1,x_3,x_5\) is
\[
 \Delta(Z)=\det\begin{pmatrix}
 1&0&0\\
 0&-z_{12}&0\\
 R_1(Z)&R_3(Z)&R_5(Z)
 \end{pmatrix}
 =-z_{12}R_5(Z),\qquad \Delta(Z_*)=-1 .
\]

\subsection*{Families commuting with a linear function}

The flag begins with a linear function. If we prescribe this function
\(x(v)\), \(v\ne0\), the same splitting that led to the quadratic
obstruction lowers the degree bound by one and the dimension by two.
Here \(M_d(m)=m_d(L_m)-\binom m2\) counts the directions beyond the
central coordinates, as in Section~\ref{sec:reduction}.
For \(n\ge3\) and \(d\ge2\), every Poisson-commutative subalgebra
\(B\subset S(L_n)\) generated in degrees at most \(d\) and commuting
with \(x(v)\) satisfies
\[
 \trdeg_k B\le N+1+M_{d-1}(n-2).
\]

The drop in degree is visible after specializing \(x\) at a point of
generic projected rank as in Section~\ref{sec:reduction}. In the splitting
\eqref{eq:split}, the \(U\)-component \(G(\eta,\zeta)\) of each
generator's gradient satisfies \(\eta(G)=0\). The part of this
identity linear in \(\eta\) gives \(G(0,\zeta)=0\). Every monomial
of \(G\) therefore uses at least one \(\eta\)-coordinate, leaving
degree at most \(d-2\) in \(\zeta\).

At a point of generic projected rank we may require \(\eta\ne0\).
With this \(\eta\) fixed, the components lie in the \((n-2)\)-space
\(\ker\eta\) and pair to zero for \(\zeta\), since all terms involving
\(v\) vanish. In an adapted basis we can vary \(\zeta|_{\ker\eta}\)
freely while fixing all other entries at the chosen point.
The polynomial-vector description in
Section~\ref{sec:reduction} bounds the rank of the components by
\(M_{d-1}(n-2)\). The \(kv\)-components add at most one dimension,
giving the inequality by \eqref{eq:projection}. For \(d=3\),
Theorem~\ref{thm:main} makes the bound \(N+\min\{3,b\}\), and the
flag beginning with \(e_1=v\) attains it.

\subsection*{Shifting the Pfaffian vector}

The shift by \(\eps^{45}\) on five generators supplies a cubic and a
quadratic, but no linear function. The missing \(x_1\) comes from the
flag on \(\rad\eps^{45}=\langle e_1,e_2,e_3\rangle\). In general
we combine the two constructions on a subspace \(W\subseteq V\) of
dimension \(2b-1\), hence on \(V\) itself for odd \(n\) and on a
hyperplane for even \(n\). The flag supplies the lower degrees on
\(K_W=\rad(A|_W)\). If \(\dim K_W=2s_W+1\) and
\(\rank(A|_W)=2r_W\), then \(s_W+r_W=b-1\). On restricting both
forms to \(W\), the expansion in \eqref{eq:R} becomes
\begin{equation}\label{eq:pencil}
 R_W(Z+tA)=\sum_{j=0}^{r_W} t^j u_j(Z).
\end{equation}
Each term uses \(j\) copies of \(A\), so \(u_j\) is homogeneous of
degree \(b-1-j\) in \(Z\). In the leading term,
\(A^{\wedge r_W}/r_W!\) fills a complement
of \(K_W\), leaving \(s_W\) factors of \(Z|_{K_W}\).
Consequently \(u_{r_W}\) is a nonzero constant multiple of
\(R_{K_W}(Z|_{K_W})\) for any chosen volume on \(K_W\).

The vectors at parameters \(t,t'\) pair to zero for both \(Z+tA\)
and \(Z+t'A\). Subtracting the identities and cancelling \(t-t'\)
gives orthogonality for \(A\), hence also for \(Z\). Comparison of
coefficients gives both identities for every \(u_i,u_j\).
Moreover \(Z(u_j,K_W)=0\) by the radical identity. The flag on
\(K_W\) already ends with a multiple of \(u_{r_W}\), so we need only
the remaining coefficients \(u_{r_W-1},\ldots,u_0\) when \(r_W>0\).
Pairing with \(x\) gives a bi-involutive family in degrees \(1,\ldots,b\).

Independence can be seen on a pencil whose radical vector has
distinct basis vectors as coefficients up to scale. In a decomposition
\(K_W=E\oplus kp_0\), an ordered basis of \(E\) followed by \(p_0\)
defines the flag. In a paired basis
\(p_1,q_1,\ldots,p_{r_W},q_{r_W}\) of a complement, with stars
denoting dual basis elements, the required forms on \(W\) are
\[
 A=\sum_{i=1}^{r_W}p_i^*\wedge q_i^*,\qquad
 Z=Z_E+\sum_{i=1}^{r_W}p_{i-1}^*\wedge q_i^* ,
\]
where \(Z_E\) pairs consecutive basis vectors of \(E\).
Pairing with the \(q_i\) imposes \(c_{i-1}+tc_i=0\) on the
\(p_i\)-coordinates, so the radical is generated by
\(\sum_{i=0}^{r_W}(-t)^{r_W-i}p_i\).
The Pfaffian obtained by deleting \(p_{r_W}\) is a nonzero constant
by triangularity. Thus \eqref{eq:pencil} gives this vector up to a
constant, and the appended coefficients supply \(p_1,\ldots,p_{r_W}\)
up to signs and scale. The flag already supplies \(p_0\) and \(s_W\)
independent vectors in \(E\). Any extension of \(Z\) to \(V\) now
witnesses independence together with the \(N\) central coordinates.

For odd \(n\) this construction over \(\mathbb R\) is an instance
of Lobzin's shift and stabilizer method \cite[Theorem~2]{Lobzin2025}.
The \(z_{ij}\) and \(x(R_V(Z))\) are \(N+1\) independent Casimirs,
and the stabilizer \(K_W\oplus\Lambda^2 V\) has the same index
\(N+1\) as \(L_n\) because \(K_W\) has odd dimension. The explicit
construction works over \(k\). For the upper bound we shall need
every finite member of a generic odd pencil to have maximal rank
even after imposing one irreducible equation on \(Z\).

\section{Degree bounds for odd pencils}\label{sec:odd}

In odd dimension the Pfaffian coefficients occur in the gradient
space of \emph{every} complete bi-involutive algebra \(B\).
By \eqref{eq:projection} this space \(H\) over \(K=k(x,Z)\) has
dimension \(b\) and is isotropic for both forms. For any finite
list of elements of \(B\) in degrees at most \(d\), their
\(x\)-gradients \(F_i(x,Z)\) have degree at most \(d-1\), with no
restriction on the rest of \(B\). It suffices to bound the rank of
these gradients, since the central columns add at most \(N\) to the
Jacobian rank.

For \(n=2b-1\) and \(\rank A=2r>0\), the radical \(K_0=\rad A\)
has dimension \(2s+1\), with \(s+r=b-1\). In \eqref{eq:pencil}
we have \(W=V\), \(K_W=K_0\) and \(r_W=r\). Over \(K(t)\) the
form \(Z+tA\) has maximal rank, so its radical line lies in
\(H\otimes_K K(t)\). Comparing coefficients modulo \(H\) places
every \(u_j\) in \(H\).

Under the projection \(\pi:V\to V/K_0\) the last coefficient \(u_r\)
disappears. The others give a basis of \(\pi H\), but their degrees
would tell us little if the coordinates of a polynomial gradient
in this basis could have poles. To exclude such poles we test
independence at every prime divisor.

\begin{lemma}\label{lem:primitive}
The columns \(\pi u_0,\ldots,\pi u_{r-1}\) are independent over
\(k(Z)\), and their maximal minors have no common irreducible factor
in \(k[z_{ij}]\).
\end{lemma}
\begin{proof}
If an irreducible \(p\) divided all maximal minors, the columns would
be dependent over the fraction field of \(k[z_{ij}]/(p)\). We prove
independence over each such field and over \(k(Z)\) at once.

In either case the entries of \(Z\) have transcendence degree at least
\(N-1\) over \(k\), since modulo \(p\) all variables except one
occurring in \(p\) are still independent. A drop in rank of an
odd alternating matrix costs at least three parameters. More precisely,
in size \(m\) and rank \(h\le m-3\) the transcendence degree is at most
\[
 \binom h2+h(m-h)=\binom m2-\binom{m-h}2\le\binom m2-3 .
\]
For \(h>0\), coordinate vectors forming a basis modulo the radical
give an invertible principal \(h\)-block. Its rows determine the
remaining block by skewness and the rank condition, and the count
is immediate for \(h=0\). In a basis adapted to \(K_0\), a rank drop on
\(K_0\) would therefore leave at most \(N-3\) parameters even with
all other entries free. A rank drop of \(Z+tA\) at any finite
\(t\) in the algebraic closure would leave at most \(N-2\), allowing
one more parameter to recover \(Z\). Both are impossible.

Consequently \(u_r\ne0\) and the entries of
\(u(t)=R_V(Z+tA)\) have no common zero. As the kernel over the rational
function field in \(t\) is a line, every polynomial kernel vector is
a polynomial multiple of \(u(t)\). In particular \(r\) is the least
degree of a nonzero one.

A dependence of \(u_j\) on its predecessors would let us kill the
coefficient of \(t^j\) in
\((1+c_1t+\cdots+c_jt^j)u(t)\) for suitable scalars \(c_i\).
The truncation below degree \(j\) would still solve the pencil
equation, since multiplication by \(Z+tA\) raises degrees by at
most one and the omitted coefficient at \(j\) is zero. Its constant
term \(u_0\ne0\) contradicts minimality. All \(r+1\) coefficients
are therefore independent. Their span is \(Z\)-orthogonal to \(K_0\)
and meets \(K_0\) precisely in the radical line of \(Z|_{K_0}\)
spanned by \(u_r\). The first \(r\) projections remain independent.
\end{proof}

Molev and Yakimova \cite[preprint, Lemma~2.1(ii)]{MY} give a related
differential rank criterion for Lie algebras of Kostant type with
the codimension-two property and \(\ind\mathfrak g_\xi=\ind\mathfrak g\),
where \(\mathfrak g_\xi\) is the stabilizer of the frozen argument.
Their regularity conditions on the affine pencil and the restriction
to the stabilizer correspond to the two rank counts above. Here
independence modulo each irreducible \(p\) also controls denominators.

The symplectic form induced by \(A\) bounds \(\dim\pi H\) by \(r\).
Lemma~\ref{lem:primitive} therefore gives a basis of \(\pi H\) and
leaves exactly \(b-r=s+1\) dimensions in \(H\cap K_0\), with scalars
extended to \(K\). In the expansion
\[
 \pi F_i=\sum_{j=0}^{r-1} f_{ij}(x,Z)\,\pi u_j
\]
any prime factor of a reduced denominator would divide every maximal
minor by Cramer's rule. The minors remain coprime on adjoining the
\(x_i\), so the coefficients are polynomials. Since the columns are
homogeneous and independent, their highest-degree contributions
cannot cancel. Every nonzero term satisfies
\(\deg f_{ij}+b-1-j\le d-1\).

Of the column degrees \(b-1,b-2,\ldots,s+1\), only those strictly
below \(d\) can therefore occur. Including the \(s+1\) dimensions
lost in projection gives
\[
 \dim_K\operatorname{span}\{F_i\}
 \le (s+1)+\min\{r,\max\{0,d-s-1\}\}
 =\min\{b,\max\{s+1,d\}\}.
\]
Adding \(N\) proves \eqref{eq:filtered}. Since \(r>0\) implies
\(s+1<b\), the gradients cannot span \(H\) for \(d<b\). For regular
\(A\) the rank bound is \(\min\{d,b\}\). If \(A=0\), including
\(n=1\), the filtered bound follows from completeness alone.

\section{The Pfaffian hypersurface and the degree bounds}\label{sec:even}

For \(n=2b\) the generic form \(Z+tA\) is invertible. There is no
radical line to follow, but the inverse has a pole along the Pfaffian
hypersurface. Its numerator will give a common direction there for
the gradients of a complete algebra. We keep \(K,H,F_i\) as in
Section~\ref{sec:odd} and assume \(\rank A=2r>0\), since for \(A=0\)
the bound \eqref{eq:filtered} follows from completeness.

\subsection*{A common column on the Pfaffian hypersurface}

We shall need both the existence of a primitive column and a lower
bound on its degree. The extra variables \(x,t\) in the following
lemma allow the change of coordinates \(X=Z+tA\).

\begin{lemma}\label{lem:pf-ring}
For a variable alternating matrix \(X\) of size \(2b\), the ring
\[
 S=k[x,X,t]/(\Pf X)
\]
is a unique factorization domain graded by giving \(x_i,X_{ij},t\)
degree one. Every nonzero vector in \(S^{2b}\) killed by \(X\)
has degree at least \(b-1\), where degree is the largest index of
a nonzero homogeneous component among its entries.
\end{lemma}
\begin{proof}
The coefficient of the chosen volume form in \(X^{\wedge b}/b!\)
is \(\Pf X\). For \(b=1\) the quotient simply sets \(X_{12}=0\),
and both assertions follow. For \(b\ge2\) expansion in the first
row proves irreducibility by induction. The coefficients at \(X_{13}\)
and \(X_{14}\) are, up to sign, irreducible Pfaffians on different
index sets. They are coprime, so the linear polynomial in the first
row is primitive even after setting \(X_{12}=0\). In particular
\(S\) is a domain and \(a=X_{12}\) is prime in it.

Inverting \(a\) allows us to split off the first coordinate plane.
Making the other basis vectors orthogonal to it changes the remaining
entries to
\[
 X'_{ij}=X_{ij}-(X_{1i}X_{2j}-X_{1j}X_{2i})/a\qquad(i,j>2)
\]
and gives \(\Pf X=a\Pf X'\). The change is triangular and invertible.
Hence \(S[1/a]\) is a polynomial and Laurent polynomial extension of
the smaller Pfaffian ring, with unique factorization by induction.

To descend unique factorization, consider an irreducible element of
\(S\) not associated to \(a\). It remains irreducible in \(S[1/a]\),
since clearing denominators and removing all powers of the prime
\(a\) from the numerators would give a factorization in \(S\).
It is therefore prime after localization. If it divides a product
in \(S\), it divides one factor up to a power of \(a\). Primality of
\(a\) lets us cancel that power from the cofactor. This proves
primality in \(S\), where factorizations exist by induction on degree
in the positively graded domain.

A vector of degree less than \(b-1\) lifts to a polynomial vector \(w\)
of the same degree. Then \(Xw\) has degree less than \(b=\deg\Pf X\),
so if it vanishes modulo \(\Pf X\) it already vanishes before reduction.
Generic invertibility of \(X\) forces \(w=0\).
\end{proof}

Let \(p=\Pf X\). The skew adjugate \(C(X)\) has entries
\(C_{ji}=\partial p/\partial X_{ij}\) for \(i<j\), extended by
skewness. These are signed complementary Pfaffians of degree \(b-1\).
Expansion along a row gives \(XC(X)=C(X)X=pI\), since an off-diagonal
entry repeats an index. We regard forms as matrices acting on coordinate
columns.

The adjugate allows us to follow \(X^{-1}AF_i\) up to the hypersurface
by multiplying by \(p\). Before reducing modulo \(p\), we work in
\(k[x,X,t]\), identified with \(k[x,Z,t]\) by \(X=Z+tA\).
For \(Y_i=AF_i(x,X-tA)\) the resulting columns are
\begin{equation}\label{eq:factor}
 D_i=C(X)Y_i,\qquad XD_i=pY_i .
\end{equation}
Completeness makes \(H\) Lagrangian for \(X\) over \(K(t)\).
Each \(Y_i\) annihilates \(H\) by \(A\)-isotropy, so \(X^{-1}Y_i\)
belongs to \(H\). Consequently \(D_i^{\mathsf T}Y_j=0\) as a
polynomial identity.

The \(D_i\) are radical vectors modulo \(p\), so we look for their
wedge in the first variation as in \eqref{eq:derivative}.
For \(\alpha<\gamma\) let \(\partial=\partial/\partial X_{\alpha\gamma}\),
with \(x,t\) fixed. Differentiating \(XD_j=pY_j\) before reduction
and multiplying on the left by \(D_i^{\mathsf T}\) gives
\[
 \begin{aligned}
 (D_i)_\alpha(D_j)_\gamma-(D_i)_\gamma(D_j)_\alpha
 &=D_i^{\mathsf T}(\partial X)D_j\\
 &=p\bigl(Y_i^{\mathsf T}\partial D_j+D_i^{\mathsf T}\partial Y_j\bigr).
 \end{aligned}
\]
Here \(D_i^{\mathsf T}X=-pY_i^{\mathsf T}\) and the coefficient of
\(\partial p\) vanishes by the preceding identity. In particular the
derivative of \(F_j(x,X-tA)\) occurs only in terms divisible by \(p\).
All \(2\times2\) minors vanish on passage to \(S\).

If some column survives in \(S\), dividing it by the greatest common
divisor of its entries gives a primitive vector \(w\). Every column
is proportional to \(w\) over the fraction field. As in
Proposition~\ref{prop:plane}, primitivity and unique factorization
ensure that the multipliers themselves lie in \(S\). We obtain
\begin{equation}\label{eq:primitive-factor}
 D_i=g_iw,\qquad g_i\in S,\qquad Xw=0 .
\end{equation}
The lower bound \(\deg w\ge b-1\) from Lemma~\ref{lem:pf-ring}
accounts for the entire degree of the skew adjugate. Since degrees
add in the graded domain and \(\deg D_i\le b-1+d-1\), each \(g_i\)
has a representative of total degree at most \(d-1\).

\paragraph{Recovering the projected rank.}
In the coordinates \(x,Z,t\) the equation of the hypersurface is
\(P(t)=\Pf(Z+tA)\). Its \(t\)-degree is \(r\), since the highest
nonzero exterior power of \(A\) fills a \(2r\)-dimensional complement
of \(K_0=\rad A\), leaving the Pfaffian of the generic restriction of
\(Z\) to \(K_0\). By contrast,
\begin{equation}\label{eq:adj-degree}
 \deg_t\bigl(C(Z+tA)A\bigr)\le r-1 .
\end{equation}
In a basis adapted to \(K_0\), each column of \(C\) used in the
product omits one of the \(2r\) indices supporting \(A\). At most
\(r-1\) pairs in its complementary Pfaffians can come from \(A\).

This difference of one degree identifies the kernel of the
\(K\)-linear map on \(V_K=V\otimes_k K\) given by
\begin{equation}\label{eq:phi}
 \Phi:V_K\longrightarrow \bigl(K[t]/(P)\bigr)^n,\qquad
 u\longmapsto [C(Z+tA)Au].
\end{equation}
If \(\Phi(u)=0\), then \(C(Z+tA)Au\) is divisible by \(P\) and has
smaller \(t\)-degree, so it vanishes identically. Multiplication by
\(Z+tA\) gives \(P(t)Au=0\). Hence \(\ker\Phi=K_0\otimes_k K\).

The natural map \(S\to K[t]/(P)\) takes \(D_i\) to \(\Phi(F_i)\).
If these vectors do not all vanish, they lie in the
\(K\)-span of
\[
 [w],\ [tw],\ \ldots,\ [t^{d-1}w],
\]
since the representatives of the \(g_i\) have \(t\)-degree at most
\(d-1\) after substitution. This span has dimension at most
\(\min\{r,d\}\) because \(\deg_t P=r\). We obtain the same bound on
the rank of the \(F_i\) modulo \(K_0\), also when all images vanish.
Projection loses at most \(s=b-r\) dimensions since \(Z|_{K_0}\) is
generically nondegenerate and \(H\cap K_0\) is isotropic. For regular
\(A\) this proves the required rank bound \(\min\{b,d\}\).

\subsection*{The leading coefficient for singular frozen forms}

The loss in projection matters already for \(n=8\) and \(\rank A=4\).
Here \(r=s=2\). For cubics the preceding estimate allows two directions
modulo \(K_0\) and two more in \(K_0\). Together with the \(28\)
central coordinates this gives \(32\), the threshold for completeness.
The sharp bound is \(31\). The missing restriction comes from the
leading coefficient of \(P\), which now has positive degree in \(Z\).

For \(1\le r<b\) we have \(\dim K_0=2s\). In an adapted basis
let \(Z_{K_0,*}=(M\;Y)\) denote the last \(2s\) rows of \(Z\), with
\(Y\) the alternating block on \(K_0\). The coefficient
\(f=[t^r]P(t)\) is a nonzero constant times \(\Pf Y\), hence
irreducible of degree \(s\). The same degree occurs in the kernel
of these rows.

\begin{samepage}
\begingroup
\setlength{\spaceskip}{0.30em plus 0.05em minus 0.08em}
\begin{lemma}\label{lem:rows}
A nonzero polynomial vector \(y\in k[x,z]^n\) satisfying
\(Z_{K_0,*}y=0\) has degree at least \(s\).
\end{lemma}
\endgroup
\begin{proof}
Every monomial \(m\) occurring in a nonzero component \(y_j\) must
involve each prescribed row index \(i\ne j\). Otherwise in the
equation \(\sum_\ell z_{i\ell}y_\ell=0\) the monomial \(z_{ij}m\)
could come only from \(z_{ij}y_j\), up to sign. Since \(m\) involves
at least \(2s-1\) distinct row indices and each variable accounts for
at most two, we have \(\deg m\ge s\). The adjugate identity
\(YC(Y)=(\Pf Y)I\) gives a vector attaining equality,
\[
 y=\bigl((\Pf Y)u_0,-C(Y)Mu_0\bigr),\qquad 0\ne u_0\in k^{2r}.\qedhere
\]
\end{proof}
\end{samepage}

We claim that the \(F_i\) have rank at most \(\max\{1,d-s\}\)
modulo \(K_0\). A larger rank would force a multiplier of high
\(t\)-degree in \eqref{eq:primitive-factor}. We compare its
leading coefficient with \(f\) in the polynomial ring \(k[x,Z]\),
where divisibility by \(f\) still imposes a condition.

Suppose the rank exceeds \(a=\max\{1,d-s\}\). Some \(D_i\) survives
in \(S\). If \(\deg w=\ell=b-1+q\), with \(q\ge0\), the \(g_i\)
have representatives of total degree at most \(d-1-q\). At least one
such representative \(G\) has \(t\)-degree \(j\ge a\). Otherwise all
the images under \(\Phi\) would lie in the span of
\([w],\ldots,[t^{a-1}w]\). The leading coefficient \(G_j\) of \(G\)
satisfies
\[
 0\le\deg G_j\le d-1-q-j\le s-1-q<s ,
\]
so \(f\nmid G_j\) and \(q\le s-1\).

Among lifts of \(w\) of total degree \(\ell\) in \(k[x,Z,t]^n\),
let \(W(t)\) have least \(t\)-degree \(m\), with leading coefficient
\(W_m\). The vector \((Z+tA)W\) is nonzero by generic invertibility
and divisible by \(P\), whence \(m\ge r-1\). For the index \(i\)
corresponding to \(G\), the factorization in \(S\) gives
\[
 GW\equiv C(Z+tA)AF_i(x,Z)\pmod{P(t)} .
\]
Since \(j\ge1\), the left side has \(t\)-degree \(m+j\ge r\),
whereas the right side has degree at most \(r-1\) by
\eqref{eq:adj-degree}. The leading coefficient of the difference
is therefore \(G_jW_m\). Since \(f\mid G_jW_m\) and \(f\nmid G_j\),
primality gives \(f\mid W_m\) entry by entry.

If \(m\ge r\), the lift
\[
 W-t^{m-r}P(t)\,W_m/f
\]
has smaller \(t\)-degree without increasing total degree, since
\(\deg W_m\le\ell-m\) and \(\deg P=b=r+s\).
It cannot have total degree below \(\ell=\deg w\). Minimality
therefore forces \(m=r-1\), so
\[
 (Z+tA)W=P(t)c,\qquad AW_m=fc
\]
for a covector \(c\) independent of \(t\). The second identity says
that \(c\) annihilates \(K_0\). In the last \(2s\) rows the first
identity now gives \(Z_{K_0,*}W=0\). In particular \(W_m/f\) is
a nonzero polynomial vector killed by these rows, of degree at most
\(\ell-(r-1)-s=q\le s-1\), contrary to Lemma~\ref{lem:rows}.

Restoring at most \(s\) dimensions gives the rank bound
\(s+\max\{1,d-s\}=\max\{s+1,d\}\). Together with \(\dim H=b\)
and the \(N\) central columns this proves \eqref{eq:filtered} in
even dimension. In the example above only one projected direction
is available to cubics.

\subsection*{Sharpness and the low-degree reduction in both parities}

For each \(A\), the complete family of Section~\ref{sec:attain}
supplies \(N+\min\{d,b\}\) independent elements of degree at most \(d\).
It attains \eqref{eq:filtered} simultaneously for all \(d\ge s+1\).
When \(s+1<b\) and \(d<b\), the bound is strictly less than \(N+b\)
in every complete bi-involutive algebra. Since a generating set
contains a transcendence basis, no such algebra can be generated in
degrees at most \(d\). The least generating degree is \(b\) for odd \(n\)
with \(A\ne0\) and for even \(n\) with \(\rank A\ge4\).
When \(n\le6\), Theorem~\ref{thm:main} gives the same conclusion
for every \(A\) since \(b\le3\).

Below the threshold \(s+1\), the bound in \eqref{eq:filtered} can
overestimate the length, as it did for linear functions on \(L_5\).
When \(A=0\), the elements of degree at most \(d\) in a complete
bi-involutive algebra generate a Poisson-commutative algebra of
transcendence degree at most \(m_d(L_n)\). Conversely, the polynomial
vectors realizing \(M_d(n)\) in Section~\ref{sec:reduction} give,
with the central coordinates, an independent list of length
\(m_d(L_n)\) inside a complete algebra for every \(d\).

For \(A\ne0\) and \(d\le s+1\) the projection estimates explain why
the same odd number \(m=2s+1\) occurs in \eqref{eq:smaller} in both
parities. In odd dimension the gradients lie in \(K_0=\rad A\), of
dimension \(m\). In even dimension \(\dim K_0=m-1\), and at most
one direction survives modulo \(K_0\).

The difficulty in applying the single-bracket bound is to retain the
rank while varying a form on a fixed \(m\)-space. At a point
\((x',Z')\) of generic rank for the \(F_i\) we fix \(x=x'\), requiring
also that \(Z'|_{K_0}\) be nondegenerate in the even case.
If \(n\) is odd, varying only the block of \(Z\) on \(K_0\)
in an adapted basis preserves isotropy and retains
the required rank at \(Z'\). The resulting vectors on \(K_0\) have
degree at most \(d-1\). Their rank is therefore at most
\(M_d(m)=m_d(L_m)-\binom m2\) by Section~\ref{sec:reduction}.

If \(n\) is even, the projected line may move as \(Z\) varies.
In a complement of \(K_0\) with basis \(e,c_2,\ldots,c_{2r}\),
let \(e\) lift the projected line at \((x',Z')\) if the image there
is nonzero. Since \(Z'|_{K_0}\) is nondegenerate, adding vectors of
\(K_0\) to the \(c_j\) makes \(Z'(c_j,K_0)=0\). Now only the block on
\(U=K_0+ke\) varies, and we project the \(F_i\) onto \(U\) along
the \(c_j\).

This projection preserves every pairing. The components complementary
to \(K_0\) span at most a line throughout the slice, since their
\(2\times2\) minors vanish identically. They pair to zero both
before and after projection, and the discarded components stay
orthogonal to \(K_0\). At the chosen point nothing is discarded.
The projected vectors on \(U\) still have degree at most \(d-1\)
in \(Z|_U\), giving the same bound \(M_d(m)\).

To attain \(N+M_d(m)\) we need an odd-dimensional \(W\) as in
Section~\ref{sec:attain} with \(\dim K_W=m\). For odd \(n\) we have
\(W=V\). For even \(n\), omitting the second vector of one paired
plane of \(A\) leaves its first vector in the radical of the
restriction, giving the required hyperplane \(W\).

In place of the flag on \(K_W\), we start with \(M_d(m)\) independent
polynomial vectors of degree at most \(d-1\) realizing the maximum
of Section~\ref{sec:reduction} for \(Z|_{K_W}\). Pairing these vectors
with \(x|_{K_W}\) and adjoining all \(N\) central coordinates gives
the required low-degree list. Over the fraction field of the central
coordinates on \(K_W\) we extend the isotropic span to dimension
\(s+1\), clearing denominators only in the added vectors. The pencil
coefficients \(u_{r_W-1},\ldots,u_0\), when present, are orthogonal
to \(K_W\) for both forms and independent modulo \(K_W\) by
Lemma~\ref{lem:primitive} applied on \(W\). Pairing the new vectors
with \(x\) completes the family since \(s+1+r_W=b\). This proves
\eqref{eq:smaller}.

For even \(n\) and \(\rank A=2\) we have \(m=n-1\) and \(s+1=b\).
Since \(N+b\) independent elements of a complete bi-involutive algebra
themselves generate a complete one, \eqref{eq:smaller} identifies
the two least generating degrees in Theorem~\ref{thm:bi}.

\begin{samepage}
On eight generators the cubic maximum was \(31\) for frozen rank
four. For frozen rank two it is \(7+m_3(L_7)\), where the flag and
completeness give \(24\le m_3(L_7)\le25\). Deciding between \(31\)
and \(32\) is therefore exactly the single-bracket problem on
\(L_7\). The fixed-linear-function bound in Section~3 narrows the
question further: a complete cubic-generated algebra on \(L_7\) would
have to contain no noncentral affine-linear polynomial, since any such
polynomial would limit its transcendence degree to
\(21+3=24\).\nobreak\hfill\(\square\)\par
\end{samepage}

\section{The centralizer at the regular degree bound}\label{sec:rigidity}

When \(A\) is regular, the degree estimate also describes the
Lie--Poisson centralizer. In odd dimension the moving radical line
already determines the gradient space. In even dimension the generating
degree bound forces the primitive column \(w\) in
\eqref{eq:primitive-factor} to have the least possible degree \(b-1\).
Its lift then determines a constant direction in \(V\).

\begin{samepage}
\begin{proposition}\label{prop:rigidity}
Let \(B\) be complete and bi-involutive, with \(A\) regular.
Write \(k[z]=k[z_{ij}:i<j]\).
\begin{itemize}
\item For \(n=2b-1\), the Poisson centralizer of \(B\) is
\(k[z][x(u_0),\ldots,x(u_{b-1})]\) with the coefficients from
\eqref{eq:pencil} on \(V\).
\item For \(n=2b\), suppose \(B\) admits generators of degrees at most
\(b\). Put \(T=A^{-1}Z\). There is a unique line \(kv\subset V\)
such that the Poisson centralizer of \(B\) is
\[
 k[z][x(v),x(Tv),\ldots,x(T^{b-1}v)] .
\]
Every line occurs.
\end{itemize}
In both cases the displayed algebra is polynomial and bi-involutive.
\end{proposition}
\end{samepage}

\begin{proof}
Over \(K=k(x,Z)\), the maximal \(Z\)-isotropic space \(H\) contains
the radical, so \(H^{\perp_Z}=H\). By \eqref{eq:bracket} a polynomial
\(f\) centralizes \(B\) precisely when \(\partial_x f\in H\).
To recover the polynomial algebra from this condition we seek a basis
\(w_1,\ldots,w_b\) of \(H\) with entries in \(k[z]\), saturated in
the sense that
\begin{equation}\label{eq:saturated}
 H\cap k[x,z]^n=\sum_{j=1}^b k[x,z]\,w_j .
\end{equation}

Over \(k(Z)\) the independent linear forms \(y_j=x(w_j)\) extend to
a coordinate system on \(V^*\). The gradient condition makes all
derivatives in the remaining coordinates vanish. In characteristic
zero this gives \(f\in k(Z)[y_1,\ldots,y_b]\). Saturation removes
the possible denominators. In fact the coefficients of
\(\partial_x f\) in our basis are \(\partial f/\partial y_j\),
so they belong to \(k[x,z]\) by \eqref{eq:saturated} and depend
only on the \(y_j\) over \(k(Z)\). Induction on the degree in \(x\)
puts them in \(k[z][y_1,\ldots,y_b]\). Since the \(y_j\) are linear
in \(x\), Euler's formula in the \(y_j\) recovers every homogeneous
part of \(f\) of positive \(x\)-degree in the same ring. The constant
part already belongs to \(k[z]\). Conversely the \(y_j\) centralize
\(B\) and commute for both brackets by the properties of \(H\).

For odd \(n>1\), the projected basis of Section~\ref{sec:odd} lifts
to \(u_0,\ldots,u_{b-2}\). The last coefficient \(u_{b-1}\) is a
constant generator of \(\rad A\). Cramer's rule and
Lemma~\ref{lem:primitive} give polynomial coefficients after
projection, leaving a polynomial multiple of this constant vector.
This establishes \eqref{eq:saturated}, which is immediate for \(n=1\).

For \(n=2b\), finitely many gradients \(F_i\) of generators of
degrees at most \(b\) span \(H\). Since \(A\) is invertible, the
map \(\Phi\) in \eqref{eq:phi} is injective and the \(\Phi(F_i)\)
span \(b\) dimensions. In particular some \(D_i\) survives in \(S\),
so the factorization \eqref{eq:primitive-factor} applies. If
\(\deg w>b-1\), the multipliers would have representatives of
degree at most \(b-2\), allowing at most \(b-1\) independent images.
Lemma~\ref{lem:pf-ring} now forces \(\deg w=b-1\).

For a polynomial lift \(\widetilde w\) of degree \(b-1\),
\(X\widetilde w\) is divisible by \(\Pf X\) and has degree at most
\(b\). Generic invertibility gives
\[
 X\widetilde w=(\Pf X)c,\qquad \widetilde w=C(X)c
\]
for a nonzero constant covector \(c\), the second equality following
by multiplication by \(C(X)\). With \(v=A^{-1}c\), the identity
\(C(X)X=0\) in \(S\) gives \(C(X)AT=-tC(X)A\), since \(AT=Z=X-tA\).
It follows that
\[
 C(X)AT^jv=(-t)^j C(X)Av=(-t)^j w\quad\text{in }S.
\]

For any polynomial vector \(F\in H\), the first-variation argument
following \eqref{eq:factor} applies unchanged after adjoining the column
\(C(X)AF(x,X-tA)\). All \(2\times2\) minors still vanish, so this column
is a multiple of \(w\) in \(S\) by primitivity. Since the leading
coefficient \(\Pf A\) of \(P(t)\) is a unit, division by \(P\) gives
a representative \(\sum_{j=0}^{b-1}h_j(x,Z)(-t)^j\) of the multiplier
with polynomial coefficients. Hence
\[
 \Phi(F)=\Phi\Bigl(\sum_{j=0}^{b-1}h_j(x,Z)T^jv\Bigr).
\]
By injectivity, \(F\) is a polynomial combination of the \(T^jv\).
In particular their span contains the generating gradients and hence
all of \(H\). Since there are \(b=\dim H\) such vectors, they form a
basis, and the formula for arbitrary \(F\) proves \eqref{eq:saturated}.
The generators \(x(T^jv)\) are homogeneous of
degree \(j+1\), so the degree-one part of the centralizer modulo the
central coordinates recovers exactly \(kv\).

To realize a prescribed line \(kv\), it suffices to verify that
\(v,Tv,\ldots,T^{b-1}v\) are mutually orthogonal for both forms
and generically independent. Self-adjointness of \(T\) for \(A\)
gives \(A(T^iv,T^jv)=A(v,T^{i+j}v)=0\) by skewness, and \(Z=AT\)
gives the other pairing. In a symplectic basis we may arrange that
\(v\) is the sum of the first vectors in the \(b\) pairs, since any
nonzero vector extends to a symplectic basis. Specializing \(T\) to
distinct scalar operators on the pairs gives independence by the
Vandermonde determinant. The resulting family is complete, generated
in degrees at most \(b\), and its degree-one member \(x(v)\) identifies
the line in the centralizer just described.
\end{proof}

For odd \(n\ge3\) and regular \(A\), the maximality theorem for
argument shifts gives a second proof over an algebraically closed
field. To apply it we need the full polynomial Poisson center.
A polynomial \(f\) is central precisely when \(\partial_x f\) lies in
the radical line of \(Z\) over \(K\), spanned by \(R=R_V(Z)\).
The entries of \(R\) have no common nonconstant factor. For each
\(i\), the nonzero Pfaffian \(R_i\) omits every variable with index
\(i\), so a common divisor is independent of all the \(z_{ij}\).
Thus a polynomial gradient proportional to \(R\) is a polynomial
multiple of \(R\). The saturation argument following
\eqref{eq:saturated} now gives, for this single column,
\[
 S(L_n)^{L_n}=k[z][x(R)] .
\]

These \(N+1\) independent generators have degree sum \(N+b\).
The Lie algebra \(L_n\) is algebraic, with unipotent group law
\(u\cdot v=u+v+\tfrac12[u,v]\), and the singular set has codimension
at least three by the rank count in Lemma~\ref{lem:primitive}.
By the theorem of Panyushev and Yakimova \cite[Theorem~3.2]{PY},
shifting these Casimirs in direction \((0,A)\) therefore gives a
maximal Poisson-commutative algebra. By Section~\ref{sec:odd} the
\(x\)-gradients of the shifts lie in \(H\), so the shift algebra
lies in the centralizer of \(B\). The centralizer is itself
Poisson-commutative since all its \(x\)-gradients lie in \(H\).
Maximality now gives equality. Beyond \(k[z]\) the shift algebra
has one homogeneous free generator of each degree \(1,\ldots,b\).
Only the generators of degree at most \(d\) can occur in an element
of degree at most \(d\), giving the regular odd bound in
Theorem~\ref{thm:bi}.

\section{A fourteen-dimensional quotient}\label{sec:quot}

The example on \(L_5\) survives one linear relation among the
central coordinates. A relation of rank four leaves enough simple
forms to recover the common row of Proposition~\ref{prop:plane}.
What changes is the last step of that proof. In \eqref{eq:split}
the form \(\zeta\) no longer varies freely, and two independent maps
\(Q_F\) can coexist on the four-dimensional complement. Their
supporting three-spaces meet in a plane. We shall use this plane
to exclude a third independent value.

\begin{theorem}\label{thm:quot}
Let \(\dim V=5\), let \(\beta\in\Lambda^2 V\) have rank four as an
alternating form on \(V^*\), and put \(\mathfrak g=L_5/k\beta\).
Then \(\dim\mathfrak g=14\), \(\ind\mathfrak g=10\), and
\[
 m_1(\mathfrak g)=10,\qquad m_2(\mathfrak g)=11,\qquad
 m_3(\mathfrak g)=12=c(\mathfrak g).
\]
\end{theorem}

\begin{proof}
In a basis adapted to the rank-four relation we have
\(\beta=e_1\wedge e_2+e_3\wedge e_4\). The nine independent central
coordinates parametrize the hyperplane
\(D_\beta=\{Z\in\forms:Z(\beta)=0\}\).
The form \(\eps^{12}-\eps^{34}\) has rank four in \(D_\beta\),
giving index \(9+1=10\). At this form the minor
\(-z_{12}R_5(Z)\) from Section~\ref{sec:attain} equals \(1\), so
\eqref{eq:family} gives all three lower bounds with the nine central
coordinates. Since \(k\beta\) contains no nonzero simple bivector,
two constant vectors pairing to zero for all \(Z\in D_\beta\) are
dependent. This gives the linear upper bound.

If the quadratic upper bound failed, the common homogenization of
Section~\ref{sec:reduction} on \(D_\beta\) would give a three-dimensional
isotropic space \(\mathcal F\) of linear maps \(F:D_\beta\to V\)
with independent values at some point. The first difficulty in
recovering the direction \(v\) of Proposition~\ref{prop:plane} is
that the two covectors defining a simple form can no longer vary
independently.

\paragraph{The restricted row.}
On simple forms the relation becomes \(\beta(a,c)=0\).
These \(a\wedge c\) span \(D_\beta\), since all coordinate wedges
except \(\eps^{12},\eps^{34}\) are available and
\((\eps^1+\eps^3)\wedge(\eps^2-\eps^4)\) supplies their difference.
To separate the two degrees as before, we need unique factorization in
\[
 R=k[a,c]/(\beta(a,c)).
\]
A bilinear form of rank at least two is irreducible, since any
factorization would separate the two sets of variables. This applies
to \(\beta(a,c)\) even after setting \(a_1=0\), so \(R\) is a domain
and \(a_1\) is prime. Inverting \(a_1\) lets us solve for \(c_2\),
giving a Laurent polynomial ring. The prime-element argument of
Lemma~\ref{lem:pf-ring} gives unique factorization in \(R\).
The same chart shows that identities on the \(k\)-points hold in \(R\).

At a common radical value, \eqref{eq:derivative} is available only
for \(Y\in D_\beta\). This still forces dependence, since the wedge
of the values belongs to \(k\beta\). For a nonzero invisible map,
interchange of \(a,c\) again makes the two degrees of the greatest
common divisor equal. Bidegree \((1,1)\) would leave a fixed nonzero
vector annihilated by \(a\), impossible since \(k[a]\) embeds in
\(R\). Primitivity and spanning now give the conclusion of
Lemma~\ref{lem:invisible}. In particular the common primitive row
for a basis of \(\mathcal F\) cannot be constant, as this would give
two independent invisible maps. As in Proposition~\ref{prop:plane}
its bidegree is \((1,1)\), and there is a fixed \(v\ne0\) such that
\(a(v)\) divides \(a(F(a\wedge c))\) in \(R\) for every \(F\).

In the splitting \(V=kv\oplus U\), the decomposition
\(\beta=v\wedge u+B\) has \(u\in U\) and \(0\ne B\in\Lambda^2 U\),
since \(v\wedge u\) alone has rank at most two. For
\(Z=\theta\wedge\eta+\zeta\) as in \eqref{eq:split}, the equation
of \(D_\beta\) becomes
\begin{equation}\label{eq:hyper}
 \zeta(B)=-\eta(u).
\end{equation}
For any linear extension of \(F\) to all forms, lifting the
divisibility to \(k[a,c]\) gives
\[
 a(F(a\wedge c))=a(v)h(a,c)+\beta(a,c)a(w)
\]
for some \(w\in V\), since the last multiplier has bidegree \((1,0)\).
Subtracting \(Z(\beta)w\) from the extension restores \eqref{eq:row}
on \emph{every} simple form without changing \(F\) on \(D_\beta\).
Making this adjustment on a basis and extending linearly gives on
\(D_\beta\)
\begin{equation}\label{eq:qsplit}
 F(Z)=h_F(Z)v+P_F\eta+Q_F\zeta,\qquad
 Q_F\zeta=\iota_\zeta T_F,\quad T_F\in\Lambda^3 U,
\end{equation}
where \(P_F\) is skew. In fact \eqref{eq:row} puts
\(Q_F(a\wedge c)\) in the radical on \(U\), so the trilinear form
\((a,c,d)\mapsto d(Q_F(a\wedge c))\) is alternating.

\paragraph{The four-dimensional complement.}
We claim that \(F\mapsto T_F\) has rank two, with image determined
by \(B\). Every nonzero trivector on \(U\) is simple, being the
contraction of a volume multivector by a covector. Its contraction
map on two-forms therefore has rank three.

When \(T_F=T_G=0\), skewness of \(P_F,P_G\) reduces isotropy to
\(\zeta(P_F\eta,P_G\eta)=0\) subject to \eqref{eq:hyper}. At fixed
\(\eta\) the differences of admissible forms \(\zeta\) fill the
hyperplane \(B^\perp=\{\xi:\xi(B)=0\}\). Hence
\(P_F\eta\wedge P_G\eta\in kB\), forcing the wedge to vanish if
\(B\) has rank four. Otherwise \(u\ne0\) by the rank of \(\beta\).
For generic \(\eta\) the affine hyperplane \eqref{eq:hyper} then
spans all forms on \(U\), so the wedge again vanishes identically.
As in Section~\ref{sec:ranktwo}, the \(P_F\) on the kernel of
\(F\mapsto T_F\) span at most a line.

If that kernel had dimension at least two, some nonzero member would
be \(h_Fv\). Any such member would give \(\eta(Q_G\zeta)=0\) on
\(D_\beta\) for every \(G\), by cancellation of \(h_F\).
Taking differences again gives \(\eta(Q_G\xi)=0\) for every
\(\eta\) and every \(\xi\in B^\perp\). A contraction of rank three
cannot vanish on a hyperplane, so all \(T_G\) would vanish and the
values would span at most a plane. This excludes both a kernel of
dimension at least two and any nonzero member of the form \(h_Fv\).

Two independent trivectors therefore occur. Their supporting
three-spaces meet in a plane \(E=\langle p,q\rangle\), so the
trivectors can be written \(p\wedge q\wedge u_1\) and
\(p\wedge q\wedge u_2\) in a basis \(p,q,u_1,u_2\) of \(U\).
For \(y=u_1,u_2\) the contraction
\[
 Q_y\zeta=\zeta(p,q)y+\zeta(q,y)p+\zeta(y,p)q
\]
has the same form as \(G_j\) in Section~\ref{sec:ranktwo}.
In this ordered basis the calculation there gives
\[
 \zeta(Q_{u_1}\zeta,Q_{u_2}\zeta)
 =\zeta(p,q)\,\Pf_{p,q,u_1,u_2}(\zeta).
\]
At \(\eta=0\) isotropy makes this product vanish on \(B^\perp\).
Since the Pfaffian is irreducible, the linear polynomial \(\zeta(B)\)
must divide the other factor \(\zeta(p,q)\).
Thus \(kB=\Lambda^2E\). Pairing any further independent trivector
with one of the first two gives the same plane, so the image of
\(F\mapsto T_F\) is exactly \(\Lambda^2E\wedge U\), of dimension two.

After rescaling we may take \(B=p\wedge q\). The two contractions
really can occur together. For example, if
\(\beta=v\wedge u_1+p\wedge q\), the two maps
\[
 Q_{u_1}\zeta,\qquad Q_{u_2}\zeta+\eta(u_1)u_2-\eta(u_2)u_1
\]
are isotropic on \(D_\beta\). The relation \(\zeta(p,q)=-\eta(u_1)\)
puts the second value in \(E+ku_1\), where the first is radical.
At \(\eta=0\) their values generically span \(E\).

\paragraph{The mixed terms.}
For \(y=u_1,u_2\) let \(F_y\) have trivector \(p\wedge q\wedge y\),
and let \(F_0\ne0\) span the kernel of \(F\mapsto T_F\).
We use the corresponding subscripts in \eqref{eq:qsplit}.
The pairings with \(F_0\) will isolate the Pfaffian term in the
pairing of \(F_{u_1},F_{u_2}\).

Varying \(\zeta\) by \(t\xi\) with \(\xi\in B^\perp\) preserves
\eqref{eq:hyper}. The coefficient of \(t^2\) in the pairing of
\(F_0,F_y\) gives
\[
 h_0(0,\xi)\eta(e)+\xi(P_0\eta,e)=0
 \qquad\text{for } e=Q_y\xi .
\]
For generic \(\xi\in B^\perp\) the block pairing \(E\) with
\(\langle u_1,u_2\rangle\) is invertible, so the two \(Q_y\xi\) span
\(E\). By linearity in \(e\) and polynomiality in \(\xi\), the identity
holds for all \(e\in E,\ \xi\in B^\perp\). For each \(\eta\), a nonzero
\(e\in E\cap\ker\eta\) now gives \(P_0\eta\wedge e\in kB=\Lambda^2E\),
whence \(P_0\eta\in E\). The second term therefore vanishes identically,
and taking \(\eta(e)\ne0\) gives \(h_0(0,\xi)=0\). On \(D_\beta\) we may
write \(h_0=h_0(\eta)\). Since \(P_0\) is skew with image in \(E\)
and \(F_0\) cannot be \(h_0v\), rescaling \(F_0\) gives
\[
 P_0\eta=w=\eta(p)q-\eta(q)p .
\]

Since \(Q_y\zeta\) is radical on \(E+ky\), the term
\(\zeta(w,Q_y\zeta)\) vanishes. Subtracting the pairing of
\(F_0,F_y\) at \(\zeta\) from that at \(\zeta+\xi\) and using
\(\eta(Q_y\xi)=\xi(w,y)\) gives
\[
 \xi\bigl(w,P_y\eta+h_0(\eta)y\bigr)=0
 \qquad(\xi\in B^\perp).
\]
For \(w\ne0\) the same wedge argument puts \(P_y\eta+h_0(\eta)y\)
in \(E\), and polynomiality extends the inclusion to every \(\eta\).
If \(\eta\in E^\perp\), applying \(\eta\) and using skewness gives
\(h_0(\eta)\eta(y)=0\). Since \(u_1,u_2\) project to a basis of
\(U/E\), the two choices of \(y\) force \(h_0(\eta)=0\) and hence
\(P_y\eta\in E\) on \(E^\perp\).

Now \(u\notin E\) since \(\beta=v\wedge u+p\wedge q\) has rank four.
For fixed \(\eta\in E^\perp\) with \(\eta(u)\ne0\), each \(P_y\eta\)
pairs to zero with both contractions, and
\(\eta(Q_y\zeta)=\eta(y)\zeta(p,q)\) is constant. All terms in the
pairing of \(F_{u_1},F_{u_2}\) have degree at most one in the free
entries of \(\zeta\) except
\(\zeta(p,q)\Pf_{p,q,u_1,u_2}(\zeta)\).
Since \(\zeta(p,q)=-\eta(u)\), the quadratic part is \(\eta(u)\)
times the determinant of the free mixed block, contradicting isotropy.
\end{proof}

\appendix
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\section{Cubic two-forms in dimension five}\label{sec:cubic}

In dimension five the span of three independent vectors is the
kernel of a decomposable two-form. For a hypothetical isotropic triple
with independent values, the volume form makes this two-form a cubic
in \(Z\). Classifying the possible cubics will give a second proof of
the obstruction on \(L_5\), independent of Lemma~\ref{lem:invisible}
and Proposition~\ref{prop:plane}.

With \(R,\Omega\) as in \eqref{eq:family}, three pairwise isotropic
linear maps \(F_i:\forms\to V\) determine the cubic
\begin{equation}\label{eq:volume}
 D(Z)(u,v)=\Omega(F_1(Z),F_2(Z),F_3(Z),u,v).
\end{equation}
Where the values are dependent, \(D(Z)=0\). Elsewhere they span
a three-space \(H(Z)\). Completing them to a basis displays \(D(Z)\)
as a multiple of the wedge of the last two dual covectors.
Its kernel is \(H(Z)\), and only the restriction of \(Z\) to \(H(Z)\)
contributes to \(Z\wedge D(Z)\). Isotropy and decomposability give,
respectively,
\begin{equation}\label{eq:two}
 Z\wedge D(Z)=0,\qquad D(Z)\wedge D(Z)=0 .
\end{equation}
At rank two the image of \(H(Z)\) modulo \(\rad Z\) could have
dimension at most one. If \(D(Z)\ne0\) there, two constant linear
combinations of the \(F_i\) would have independent radical values.
Varying \(Z\) as in \eqref{eq:derivative} would then force every
\(Y\) to pair these values to zero. Hence \(D\) vanishes at rank
two as well as at zero.

We separate the linear conditions from the square identity.
Let \(\cD\) be the space of homogeneous cubic maps
\(D:\forms\to\forms\) satisfying
\begin{equation}\label{eq:linear}
 D(Z)=0\ \text{if }\rank Z\le2,\qquad Z\wedge D(Z)=0\ \text{for all }Z.
\end{equation}
The square identity distinguishes the cubics with a common nonzero
kernel vector. To describe them, let \(\cT\) be the space of
alternating bilinear maps \(T:V\times V\to V\) for which
\(T_r:y\mapsto T(r,y)\) has trace zero for every \(r\).

\begin{proposition}\label{prop:lift}
The assignment \(T\mapsto D_T\) given by
\begin{equation}\label{eq:DT}
 D_T(Z)(u,v)=Z(T(R(Z),u),v)+Z(u,T(R(Z),v))
\end{equation}
is an isomorphism \(\cT\to\cD\) of \(45\)-dimensional spaces.
A nonzero \(D_T\) satisfies \(D_T(Z)\wedge D_T(Z)=0\) for every
\(Z\) if and only if \(T\) has one-dimensional image. In that case
\begin{equation}\label{eq:line}
 T(r,y)=\beta(r,y)v,\qquad \beta(v,-)=0,\qquad
 D_T(Z)=\beta(R(Z),-)\wedge Z(v,-)
\end{equation}
for a nonzero \(v\in V\) and an alternating form \(\beta\).
\end{proposition}

The linear conditions alone allow tensors with larger image.
For example, the alternating tensor given by \(T(e_5,e_1)=e_1\),
\(T(e_5,e_2)=-e_2\) and zero on all other unordered basis pairs
has \(\tr T_r=0\) for every \(r\). At \(Z=\eps^{13}+\eps^{24}\)
we have \(R(Z)=-e_5\) and \(D_T(Z)=-\eps^{13}+\eps^{24}\).
Its exterior square is \(2\eps^1\wedge\eps^2\wedge\eps^3\wedge\eps^4\),
so this member of \(\cD\) cannot arise from \eqref{eq:volume}.

\subsection{Restriction to a four-dimensional quotient}\label{sec:quotient}

To prove Proposition~\ref{prop:lift} we first recover a linear
operator from the cubic. Among the forms killing a fixed \(r\ne0\),
those of rank at most two form a single quadric. Its defining
Pfaffian will account for two of the three degrees.

Let \(W_r=V/kr\) and \(E_r=\Lambda^2 W_r^*\), viewed
as a subspace of \(\forms\). The four-form \(\omega_r=\iota_r\Omega\)
descends to a volume form on \(W_r\), with Pfaffian \(p_r\) given by
\begin{equation}\label{eq:pr}
 \tfrac12 Z\wedge Z=p_r(Z)\omega_r,\qquad
 R(Z)=p_r(Z)r\qquad (Z\in E_r).
\end{equation}
In an ordered quotient basis with entries \(a,b,c,d,e,f\) of \(Z\)
in positions \(12,13,14,23,24,34\), the polynomial \(p_r\) is
\(q=af-be+cd\) divided by the volume coefficient of \(\omega_r\).
Its zeros are exactly the forms of rank at most two.

For \(D\in\cD\), each component \(g\) of \(D|_{E_r}\) vanishes
on \(q=0\). After inverting \(a\), the remainder on division in
\(f\) by \(q/a\) is the value at \(f=(be-cd)/a\). It vanishes
identically because \(k\) is infinite. Hence \(q\) divides \(a^m g\)
for some \(m\), and coprimality of \(a,q\) gives \(q\mid g\).
By homogeneity there is a unique linear map \(M_r\) such that
\begin{equation}\label{eq:division}
 D(Z)=p_r(Z)M_r Z\qquad(Z\in E_r).
\end{equation}
In fact \(M_r\) takes values in \(E_r\). Inserting \(r\) into
\(Z\wedge D(Z)=0\) gives \(Z\wedge\iota_r D(Z)=0\), where
\(\iota_r D(Z)\) descends to \(W_r\). When \(p_r(Z)\ne0\), wedging
with \(Z\) is injective on one-forms there. In a paired basis with
\(Z=\eps^{12}+\eps^{34}\) the four basis covectors give four distinct
basis triples up to sign. Thus \(\iota_r M_r Z=0\) on this open set
and hence everywhere.

The symmetric pairing \(\pair{X}{Y}\omega_r=X\wedge Y\) on \(E_r\)
is nondegenerate, since each basis two-form pairs with its complement.
Cancelling \(p_r\) gives \(\pair{Z}{M_r Z}=0\), so polarization
makes \(M_r\) skew for this pairing. In dimension four such operators
come from trace-zero endomorphisms of \(W_r\). The action of
\(B\in\End(W_r)\) is
\begin{equation}\label{eq:rho}
 (\rho(B)Z)(u,v)=Z(Bu,v)+Z(u,Bv).
\end{equation}
On wedges this acts by applying \(B^*\xi=\xi\circ B\) to one factor
at a time and summing. On the top wedge it acts by \(\tr B\), so
\(\rho(B)\) is skew for the pairing whenever \(\tr B=0\).

The action determines \(B\). In a quotient basis \(u_i\) with dual
\(\theta^i\), contraction of \eqref{eq:rho} recovers
\(B_{ai}=\theta^a(Bu_i)\) by the identity
\begin{equation}\label{eq:inverse}
 \sum_{b=1}^4
 \bigl(\rho(B)(\theta^a\wedge\theta^b)\bigr)(u_i,u_b)
 =2 B_{ai}+\delta_{ai}\tr B .
\end{equation}
The four contributions are \(4B_{ai}\), \(-B_{ai}\),
\(\delta_{ai}\tr B\), and \(-B_{ai}\). Summing over \(a=i\)
gives \(6\tr B\), so \(\rho\) is injective even on all endomorphisms.
The trace-zero space has dimension \(4^2-1=15\), and the skew
operators on \(E_r\) have dimension \(\binom62=15\), by identification
with alternating bilinear forms. There is consequently a unique
\(B_r\) with
\begin{equation}\label{eq:Br}
 \tr B_r=0,\qquad M_r=\rho(B_r).
\end{equation}

\subsection{Reconstruction from first derivatives}\label{sec:pencils}

The quotient operators have a direct interpretation for cubics of
the form \(D_T\). If \(T\in\cT\) and \(r\ne0\), then \(T_r\) kills
\(r\) and induces a trace-zero map \(C_r\) on \(W_r\).
Substitution of \eqref{eq:pr} into \eqref{eq:DT} gives
\begin{equation}\label{eq:restrict}
 D_T(Z)=p_r(Z)\rho(C_r)Z\qquad(Z\in E_r).
\end{equation}
Since every alternating form on \(V\) has a nonzero radical vector,
skewness of \(\rho(C_r)\) gives \(Z\wedge D_T(Z)=0\) on all of
\(\forms\). Vanishing at rank at most two follows from \(R(Z)=0\)
there, so \(D_T\in\cD\). Cancellation of \(p_r\) and injectivity
of \(\rho\) identify \(C_r\) with the operator \(B_r\) of \(D_T\).
In particular \(D_T=0\) implies that \(T(r,y)\) belongs to \(kr\)
and, by alternation, to \(ky\). It vanishes for independent arguments
and hence for all arguments, proving injectivity.

Conversely, for a given \(D\in\cD\) the operator \(B_r\) prescribes
the class of \(T(r,s)\) modulo \(kr\), while alternation prescribes
its class modulo \(ks\) through \(-B_s\). To compare the two
prescriptions we vary a rank-two form whose radical contains both
\(r\) and \(s\).

For such a form \(Z\) with \(K=\rad Z\), the restriction to a
complement \(H\) of \(K\) is a volume form on the plane \(H\).
We may therefore write
\(\Omega=Z\wedge\nu\), where \(\nu\) is a volume form on \(K\)
extended to vanish on \(H\). The variation \(Y_r=\iota_r\nu\)
depends linearly on \(r\in K\) and satisfies
\[
 Z\wedge Y_r=\iota_r\Omega,\qquad
 Y_r\wedge Y_r=0,\qquad Z\wedge Z=0.
\]
The sign in the first identity is positive since \(Z\) has even
degree, and the second uses \(\dim K=3\). For \(r\ne0\) the pencil
\(Z+tY_r\) lies in \(E_r\) and has \(p_r(Z+tY_r)=t\). The coefficient
of \(t\) in \eqref{eq:division} is therefore
\[
 M_r Z=dD_Z(Y_r).
\]
In particular \(r\mapsto M_r Z\), extended by zero at \(r=0\), is
linear on \(K\). Polarizing \(\iota_r M_r Z=0\) there gives
\(\iota_s M_r Z+\iota_r M_s Z=0\).

For independent \(r,s\in V\) let \(b_r(s),b_s(r)\) represent
\(B_r(\bar s),B_s(\bar r)\) in the respective quotients. The
compatibility we need is
\begin{equation}\label{eq:compat}
 b_r(s)+b_s(r)\in\operatorname{span}\{r,s\}.
\end{equation}
Every nonzero alternating form on the three-dimensional quotient
\(V/\operatorname{span}\{r,s\}\) pulls back to a form \(Z\) of rank
two. The polarized identity and \eqref{eq:rho} imply
\(Z(b_r(s)+b_s(r),-)=0\) for every such \(Z\). Their common radical
on the quotient is zero, proving \eqref{eq:compat}.

In fact the five operators \(B_{e_i}\) determine \(D\). If they
all vanish, \eqref{eq:compat} says that \(B_r\) preserves every
nonzero projected coordinate line in \(W_r\). When all \(r_i\ne0\),
the first four projected vectors form a basis and the fifth is
a combination of them with every coefficient nonzero. A diagonal
operator preserving the fifth line is scalar, hence zero by its
trace. For \(r=R(Z)\) this gives \(D(Z)=0\) wherever all coordinates
of \(R(Z)\) are nonzero. Their product is a nonzero polynomial by
\eqref{eq:pf}, so \(D=0\).

It therefore suffices to realize just these five operators. For
\(i\ne j\) they prescribe two affine lines for \(T(e_i,e_j)\),
\[
 \begin{aligned}
 T(e_i,e_j)&\equiv b_{e_i}(e_j)  &&\pmod{ke_i},\\
 T(e_i,e_j)&\equiv -b_{e_j}(e_i) &&\pmod{ke_j}.
 \end{aligned}
\]
The lines meet by \eqref{eq:compat}, and their directions intersect
trivially, so the solution is unique. Interchanging \(i,j\)
negates the solution, and with zero diagonal these values extend
bilinearly to an alternating tensor. Since \(T_{e_i}\) kills \(e_i\)
and induces \(B_{e_i}\), we have \(\tr T_{e_i}=\tr B_{e_i}=0\) for
each \(i\), whence \(T\in\cT\) by linearity. By \eqref{eq:restrict}
all five operators of \(D-D_T\) vanish, proving surjectivity.

The isomorphism reduces the dimension count to the trace map
\(T\mapsto(r\mapsto\tr T_r)\) on all alternating tensors.
This map is onto \(V^*\), since for \(\ell\in V^*\) the tensor
\[
 S_\ell(r,y)=\ell(r)y-\ell(y)r
 \quad\text{satisfies}\quad \tr(S_\ell)_r=4\ell(r).
\]
Hence \(\dim\cD=\dim\cT=5\binom52-5=45\).

\paragraph{An inverse by contraction.}
The reconstruction also gives an intrinsic formula. For fixed \(y\),
the bivector \(s_y(r)=r\wedge b_r(y)\) is independent of the lift
of \(B_r(\bar y)\). By the isomorphism just proved,
\(s_y(r)=r\wedge T(r,y)\), a polynomial extending to \(r=0\).
On polynomial multivectors let
\(\delta=\sum_i\iota_{\eps^i}\partial/\partial r_i\).
For a \(p\)-vector \(S\) homogeneous of degree \(d\) in \(r\),
\begin{equation}\label{eq:euler}
 \delta(r\wedge S)=(5-p+d)S-r\wedge\delta S .
\end{equation}
In the product rule the terms from differentiating \(r\) sum to
\(5S-\sum_i e_i\wedge\iota_{\eps^i}S=(5-p)S\), while those from
differentiating \(S\) give \(dS-r\wedge\delta S\) by Euler's formula.
For \(S(r)=T(r,y)=-T_y r\) the divergence is \(-\tr T_y=0\), so
\eqref{eq:euler} with \(p=d=1\) gives the inverse formula
\[
 T(r,y)=\tfrac15(\delta s_y)(r).
\]

\subsection{The square identity and the fixed line}\label{sec:line}

The Pl\"ucker relation \(D(Z)\wedge D(Z)=0\) says that each nonzero
value is decomposable. On a four-dimensional quotient this condition
makes the image of \(M_r\) totally isotropic for the wedge pairing.
We first translate that restriction into a statement about \(B_r\).

\begin{lemma}\label{lem:nonlinear}
If \(D\in\cD\) also satisfies \(D(Z)\wedge D(Z)=0\) for every \(Z\),
then for every nonzero \(r\)
\begin{equation}\label{eq:rank}
 B_r^2=0,\qquad \rank B_r\le1.
\end{equation}
\end{lemma}
\begin{proof}
On \(E_r\), cancellation of \(p_r^2\) in the square identity gives
\(\pair{M_r Z}{M_r Z}=0\) for every \(Z\). By polarization and
skewness,
\[
 0=\pair{M_r X}{M_r Y}=-\pair{X}{M_r^2Y},
\]
so nondegeneracy gives \(M_r^2=0\).

To recover the restriction on \(J=B_r^*\), we may triangularize
\(J\) over an algebraic closure, since vanishing of entries and
minors descends to \(k\). If the diagonal entries of \(J\) are
\(\lambda_i\), the induced triangular matrix of \(M_r\) on wedges
has diagonal entries \(\lambda_i+\lambda_j\) for \(i<j\).
All six sums vanish. Combining the three sums for any three distinct
indices gives \(2\lambda_i=0\), so \(J\) is nilpotent.

If \(J^2\ne0\), a chain ends in three independent vectors with
\(Jc=b,\ Jb=a,\ Ja=0\). But then
\[
 M_r(b\wedge c)=a\wedge c,\qquad M_r^2(b\wedge c)=a\wedge b\ne0 .
\]
Hence \(J^2=0\), and the derivation rule yields
\[
 0=M_r^2(\xi\wedge\eta)
 =J^2\xi\wedge\eta+2J\xi\wedge J\eta+\xi\wedge J^2\eta
 =2J\xi\wedge J\eta .
\]
Since any two images of \(J\) are dependent, \(J\) has rank at most
one. Both this bound and the square-zero identity pass to \(B_r\)
by transposition, proving \eqref{eq:rank}.
\end{proof}

For \(D_T\ne0\) satisfying the square identity, the quotient bound
lifts to \(T_r\) itself. In fact \(\im T_r\) meets \(kr\) trivially
for \(r\ne0\). Otherwise \(T(r,y)=r\) for some \(y\) independent of
\(r\), and \(B_y\) would send the nonzero class of \(r\) to its
negative, contrary to Lemma~\ref{lem:nonlinear}. It follows that
\(\rank T_r=\rank B_r\le1\) and \(T_r^2=0\), since
\(\im T_r^2\subset kr\cap\im T_r\).

Alternation forces all the nonzero image lines to coincide. For
\(v=T(a,b)\ne0\), both \(T_a\) and \(T_b\) have image \(kv\).
If \(T_x\) had a different nonzero image line, \(T(x,a)\) and
\(T(x,b)\) would belong to the intersection of the two lines and
hence vanish. Then \(T_{x+a}b=v\), so \(\im T_{x+a}=kv\), and the
difference \(T_x=T_{x+a}-T_a\) would also take values in \(kv\).

We therefore have \(T(r,y)=\beta(r,y)v\) for an alternating scalar
form \(\beta\), obtained by applying a functional with value one at
\(v\). The trace of \(T_r\) is \(\beta(r,v)=0\), and substitution
in \eqref{eq:DT} gives \eqref{eq:line}. Conversely, for any
\(T\in\cT\) with one-dimensional image the same trace calculation
gives \(\beta(v,-)=0\), and the wedge in \eqref{eq:line} has square
zero. This proves Proposition~\ref{prop:lift}.\hfill\(\square\)

In particular \(v\) belongs to the kernel of \(D_T(Z)\) for every \(Z\).
Conversely, if \(D\in\cD\) has a fixed nonzero kernel vector \(v\),
then \eqref{eq:division} and \(M_r(E_r)\subset E_r\) put \(R(Z)\)
in the kernel as well. Generically \(R(Z)\) is independent of \(v\),
since the radical of a rank-four form can be any line. The two
kernel vectors leave at most three dimensions for the rank, which
is even. Hence \(D(Z)\) has rank at most two generically and its
square vanishes identically.

\paragraph{Application to the triple.}
If the cubic \eqref{eq:volume} is nonzero somewhere, its fixed
kernel vector \(v\) lies in \(H(Z)\) wherever \(D(Z)\ne0\).
Isotropy gives \(Z(v,F_i(Z))=0\) on this open set and hence everywhere.
In \eqref{eq:split} this means
\(\eta(P_{F_i}\eta)+\eta(Q_{F_i}\zeta)=0\). Separating the terms
independent of \(\zeta\) from the linear terms shows that \(P_{F_i}\)
is skew and \(Q_{F_i}=0\). For fixed \(\eta\) we are left with
\(\zeta(P_{F_i}\eta,P_{F_j}\eta)=0\) for arbitrary \(\zeta\).
The projected vectors span at most a line, so the original triple
spans at most a plane, a contradiction.

\subsection{An independent coefficient calculation}\label{sec:check}

The two linear conditions in \eqref{eq:linear} give a direct check on
the dimension of \(\cD\). A cubic two-form has ten components with
\(\binom{12}{3}=220\) monomials each, hence \(2200\) unknowns.
Substitution of \(z_{ij}=u_i v_j-u_j v_i\) parametrizes the full
rank-at-most-two locus. Comparing coefficients first in \(u,v\)
and then in the five components of the quartic \(Z\wedge D(Z)\)
gives the following ranks over \(\mathbb Q\).
\[
 \begin{array}{lrr}
 \hline
 \text{Equations imposed} & \text{Added rank} & \text{Nullity}\\
 \hline
 D(u\wedge v)=0 & 1750 & 450\\
 Z\wedge D(Z)=0 & 405 & 45\\
 \hline
 \end{array}
\]
The first rank can also be read off by straightening products of
three minors \(\Delta_{ij}=u_iv_j-u_jv_i\). For \(a<b<c<d\),
\[
 \Delta_{ad}\Delta_{bc}
 =\Delta_{ac}\Delta_{bd}-\Delta_{ab}\Delta_{cd}.
\]
With the columns ordered by their top indices, each inversion in
the bottom row is of the form on the left, after ordering ties.
Each replacement lowers the sum of squared index differences. The
products with both rows weakly increasing have distinct leading
monomials in lexicographic order \(u_1>\cdots>u_5>v_1>\cdots>v_5\),
since the leading terms \(u_i v_j\) record both sorted rows.
Counting by the middle column \((j,t)\) gives
\[
 \sum_{1\le j<t\le5}
 \Bigl(\sum_{i=1}^j(t-i)\Bigr)
 \Bigl(\sum_{h=t}^5(h-j)\Bigr)=175
\]
independent restrictions per component.

The companion program \texttt{verify.py} computes both ranks by
integer elimination on the full system. Independently, it constructs
a basis of the scalar kernel on the chart \(u=(1,0,a,b,c)\),
\(v=(0,1,d,e,f)\) and checks all \(45\) basis elements on the full
cone. The wedge map on the resulting \(450\) columns again has rank
\(405\). On the tensor side, with
\(\tau(T)(r)=\tr T_r\), the map \(T\mapsto4T-S_{\tau(T)}\)
takes the elementary tensors to a spanning set of \(\cT\), since
its image has trace zero and it acts on \(\cT\) by multiplication
by four. The corresponding cubic columns satisfy the linear
equations and have rank \(45\). These rational ranks persist over
\(k\) by the minor criterion. The square identity is a separate
nonlinear condition.

\section*{Formalization}
The \href{https://doi.org/10.5281/zenodo.25791364}{archived Lean~4 development}
proves Theorems~\ref{thm:main}, \ref{thm:bi} and~\ref{thm:quot},
all three propositions and all six lemmas. It also proves the bound
in Section~\ref{sec:attain} for families commuting with a fixed
\(x(v)\), \(v\ne0\), and its sharpness in degree three.
The archive's statement index lists the corresponding declarations.
For Theorem~\ref{thm:quot} the formal proof uses mixed variations on
the central hyperplane in place of factorization on restricted simple forms.
The rational coefficient calculations and finite examples checked
by \texttt{verify.py} are separate from the Lean proofs.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\AddToHook{env/thebibliography/begin}{\raggedright}

\end{document}